\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Ideal-Theoretic Converse for Gauss Sums}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li and Pingzhi Yuan},
  pdftitle={An Ideal-Theoretic Converse Theorem for Gauss Sums in Prime-Degree Extensions of Prime Fields},
  pdfsubject={Gauss sums and the prime-field converse problem},
  pdfkeywords={Gauss sums, finite fields, Dirichlet characters, converse theorem}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\proofstep}[1]{\par\addvspace{3pt}\needspace{2\baselineskip}\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\readinghead}[1]{\par\addvspace{4pt}\needspace{2\baselineskip}\noindent\textbf{#1.}\enspace\ignorespaces}

\begin{document}
\title{An Ideal-Theoretic Converse Theorem for Gauss Sums in Prime-Degree Extensions of Prime Fields}
\author{Yangcheng Li\thanks{Corresponding author. Email: \texttt{liyc@m.scnu.edu.cn}.}\quad
Pingzhi Yuan\thanks{Email: \texttt{yuanpz@scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $p$ and $n$ be primes. We prove that the principal ideals of
norm-twisted Gauss sums determine multiplicative characters of
$\F_{p^n}^\times$ up to Frobenius conjugacy. This establishes the
prime-base-field case of the Nien--Zhang conjecture in a stronger
form, without assuming regularity. The proof relies on a new
rigidity theorem for digit sums. In odd prime degree, we further
show that at most two adaptive ideal observations suffice to
recover an unknown Frobenius orbit, and that this bound is sharp.
We also obtain an ideal-theoretic finite-field $n\times 1$ local
converse and construct exponentially large families of
counterexamples to the converse over $\F_4$, even in prime degree
and with a prescribed restriction to $\F_4^\times$.
\end{abstract}


\section{Introduction}\label{sec:introduction}

The converse problem for Gauss sums arises naturally from the local
converse problem for general linear groups over finite fields.
By Green's parametrization \cite{Green1955}, irreducible cuspidal
representations of $\mathrm{GL}_n(\F_q)$ correspond to Frobenius
orbits of regular multiplicative characters of $\F_{q^n}^\times$.
Nien \cite[Theorem~1.1]{Nien2017} expressed the
$\mathrm{GL}_1$-twisted gamma factors of these representations in
terms of norm-twisted Gauss sums. This leads to the question of
whether the corresponding family of Gauss sums determines a
regular multiplicative character up to Frobenius conjugacy, or,
equivalently, whether rank-one twists suffice to distinguish
irreducible cuspidal representations.

Nien and Zhang \cite[Conjecture~2.6]{NienZhang} conjectured that
rank-one twists distinguish regular characters in prime extension
degree over any finite base field. The prime-field specialization
is stated explicitly in \cite[Conjecture~4.1]{NienZhang}.
They established the conjecture over prime fields for degrees
at most five and in the binary case when $2^n-1$ is a Mersenne
prime. They also constructed counterexamples over $\F_3$ in
even composite degree, demonstrating the importance of the
prime-degree hypothesis. In the appendix to their paper,
Yun \cite[Theorem~A.1]{NienZhang} proved the converse for
arbitrary characters over $\F_q$ under the condition
\[
n<\frac{q-1}{2\sqrt q}+1.
\]
More recently, Adrian, Diamond, Kramer and Tam
\cite[Proposition~3.10]{Adrian2026} established the twisted
converse for arbitrary characters over prime fields when the
cyclotomic quotient $(p^n-1)/(p-1)$ is prime. In the same work,
\cite[Proposition~2.9]{Adrian2026} characterizes equality
of Gauss-sum values in terms of digit sums and additional
congruence conditions (apart from the elementary small binary
cases).

In this paper, we approach the converse problem from an
ideal-theoretic perspective. Rather than comparing the values
of Gauss sums, we ask whether the principal ideals they generate
already determine the underlying Frobenius orbit. Since passing
from algebraic numbers to principal ideals discards their unit
factors, this is a stronger converse problem. It also provides
a natural arithmetic framework in which Stickelberger's formula
can be used to study the information encoded by Gauss sums.

\subsection{The ideal-theoretic converse}

Let $p$ be a prime, $n$ a positive integer, and $K=\F_{p^n}$.
For a multiplicative character $\chi$ of $K^\times$, write
\[
G(\chi)=\sum_{x\in K^\times}\chi(x)\psi(x),\qquad
\psi(x)=\exp\left(\frac{2\pi i}{p}
\Tr_{K/\F_p}(x)\right).
\]
Let $N=N_{K/\F_p}$ be the norm map. The labelled Gauss-sum
spectrum of $\chi$ is defined by
\[
\mathcal G_p(\chi)=
\bigl(G(\chi(\eta\circ N))\bigr)_{
	\eta\in\widehat{\F_p^\times}},
\]
where $\widehat{\F_p^\times}$ denotes the group of complex
multiplicative characters of $\F_p^\times$.

Put $M=p^n-1$ and $\mathcal L_n=\Q(\zeta_M,\zeta_p)$, where
$\zeta_d=\exp(2\pi i/d)$, and let $\mathcal O_{\mathcal L_n}$
be its ring of integers. Define
\[
I(\chi)=G(\chi)\mathcal O_{\mathcal L_n},\qquad
\mathcal I_p(\chi)=
\bigl(I(\chi(\eta\circ N))\bigr)_{
	\eta\in\widehat{\F_p^\times}}.
\]
We call $\mathcal I_p(\chi)$ the ideal spectrum of $\chi$.
Throughout, spectra are compared at each label $\eta$, and
ideals are compared as principal ideals in the same number
field, rather than as ideal classes.

Both spectra are invariant under Frobenius conjugacy, since
$G(\chi^p)=G(\chi)$ and the norm lifts are Frobenius-invariant.
The labels are essential, as multiplication by a norm lift
generally permutes the entries of the spectrum. The ideal
spectrum is also independent of the choice of nontrivial
additive character of $\F_p$, since changing this character
multiplies each Gauss sum by a root of unity.

Our first main result establishes the ideal-theoretic converse
over prime fields in every prime degree.

\begin{theorem}\label{thm:intro-p}
	Let $p$ and $n$ be primes. For arbitrary multiplicative characters
	$\chi_1,\chi_2$ of $\F_{p^n}^\times$, the following are equivalent:
	\begin{enumerate}
		\item $\mathcal I_p(\chi_1)=\mathcal I_p(\chi_2)$;
		\item $\mathcal G_p(\chi_1)=\mathcal G_p(\chi_2)$;
		\item $\chi_2=\chi_1^{p^j}$ for some $0\le j<n$.
	\end{enumerate}
\end{theorem}

Theorem~\ref{thm:intro-p} establishes the prime-field conjecture
\cite[Conjecture~4.1]{NienZhang}, and hence the prime-base-field
case of \cite[Conjecture~2.6]{NienZhang}, with two strengthenings:
principal ideals replace Gauss-sum values, and regularity is not
required. It also removes the primality condition on the
cyclotomic quotient in \cite[Proposition~3.10]{Adrian2026}.
No size restriction on the base field is imposed.

\subsection{Reconstruction from few twists}

Having established the converse, we investigate how much
information is actually needed to recover a Frobenius orbit.
The complete labelled spectrum consists of $p-1$ entries.
It is therefore natural to ask whether substantially fewer
twists suffice.

We distinguish two problems: separating a specified Frobenius
orbit from all other orbits, and reconstructing an unknown
orbit from successive observations.

\begin{theorem}\label{thm:pointwise}
	Let $p$ be a prime and $n$ an odd prime. For every multiplicative
	character $\chi$ of $\F_{p^n}^\times$, there exists
	$\eta_\chi\in\widehat{\F_p^\times}$ such that, for every
	multiplicative character $\chi'$ of $\F_{p^n}^\times$,
	\[
	I\bigl(\chi(\eta_\chi\circ N)\bigr)
	=
	I\bigl(\chi'(\eta_\chi\circ N)\bigr)
	\quad\Longleftrightarrow\quad
	\chi'=\chi^{p^j}\quad\text{for some }0\le j<n.
	\]
\end{theorem}

While the separating twist in
Theorem~\ref{thm:pointwise} may depend on the target orbit,
the following result allows the twist to be selected using
only previously observed information.

\begin{theorem}\label{thm:adaptive}
	Let $p$ be prime and $n$ an odd prime. There is a function
	$\eta:\operatorname{Im}(I)\to\widehat{\F_p^\times}$, depending
	only on $p,n$, such that the map
	\[
	\chi\longmapsto
	\bigl(I(\chi),\ I(\chi(\eta(I(\chi))\circ N))\bigr)
	\]
	is injective on Frobenius orbits. Thus at most two labelled
	ideal observations determine an unknown orbit, with the
	second label chosen from the first observation. The bound
	two is optimal uniformly in $p,n$. In degree two, the
	two-observation assertion is false in general.
\end{theorem}

Here an observation consists of the entire principal ideal.
Although two fixed labels need not suffice in general, we
show that two labels chosen in advance suffice whenever the
restriction $\chi|_{\F_p^\times}$ is prescribed
(Corollary~\ref{cor:known-central}). These results also yield
corresponding ideal-theoretic local converse theorems for
cuspidal representations of $\mathrm{GL}_n(\F_p)$.

\subsection{Counterexamples over nonprime fields}

A natural question is whether
Theorem~\ref{thm:intro-p} extends to arbitrary finite base
fields. We show that the prime-base-field hypothesis is
essential, even for the original converse formulated in
terms of Gauss-sum values.

Using the classical semiprimitive evaluation of Gauss sums
\cite{HasseDavenport}, we construct exponentially large
families of distinct regular Frobenius orbits with identical
labelled spectra over $\F_4$.

\begin{proposition}\label{prop:nonprime-counterexamples}
	Let $n\ge5$ be prime, $K=\F_{4^n}$ and $N_4=N_{K/\F_4}$.
	Use the additive character
	$\psi_K(x)=(-1)^{\Tr_{K/\F_2}(x)}$ to form Gauss sums over $K$.
	For every character $\rho$ of $\F_4^\times$, there are at least
	\[
	\frac{2^n-2}{3n}
	\]
	distinct regular $4$-Frobenius orbits of characters $\chi$ of
	$K^\times$ with $\chi|_{\F_4^\times}=\rho$ and
	\[
	G(\chi(\eta\circ N_4))=2^n
	\qquad(\eta\in\widehat{\F_4^\times}).
	\]
	In particular, the same labelled spectrum occurs on at least
	$(2^n-2)/n$ distinct regular orbits without a prescribed
	restriction.
\end{proposition}

Consequently, the general finite-field formulation of the
Nien--Zhang conjecture fails, even in prime degree and with
a prescribed central character. Together with
Theorem~\ref{thm:intro-p}, this reveals a fundamental
distinction between prime and nonprime base fields.

\subsection{The main arithmetic ingredient}

The principal difficulty in proving the converse is to handle
characters of arbitrary order. When the cyclotomic quotient
is composite, a norm twist cannot in general bring a character
to full order. One must therefore establish rigidity at
smaller character orders, without restrictions on their
prime factorization.

Our main arithmetic ingredient is a digit-sum rigidity theorem
(Theorem~\ref{thm:uniform-pary}). Let $r>1$ be odd and coprime
to $p$, and suppose that the multiplicative order of $p$
modulo every prime-power factor of $r$ is the same odd integer
$h\ge3$. We prove that the function
\[
u\longmapsto
s_p\left(\frac{p^h-1}{r}[u]_r\right),
\qquad u\in U_r=(\Z/r\Z)^\times,
\]
where $s_p$ denotes the base-$p$ digit sum and $[u]_r$ the
least nonnegative residue, has multiplier stabilizer exactly
$\langle p\bmod r\rangle$.

The proof combines Stickelberger's formula, Fourier analysis
on finite abelian groups and nonvanishing of Dirichlet
$L$-values. The passage to digit sums and the Fourier criterion
for their multiplier stabilizer are based on existing arithmetic
results. Building on earlier work on pure Gauss sums
\cite{Evans1981,LemkeOliver2011,Aoki2004,Aoki} and Momihara's
coset-constancy criterion
\cite[Proposition~3.5]{Momihara}, we establish that the relevant
nonvanishing Fourier characters generate the full dual of
the Frobenius quotient. This rigidity result, which does not
require $h$ to be prime, is also of independent arithmetic
interest.

The paper is organized as follows.
Section~\ref{sec:digit-ideals} translates Gauss-sum ideals
into digit-sum profiles, and Section~\ref{sec:fourier}
establishes the rigidity theorem.
Section~\ref{sec:converse} proves the main converse theorem.
Section~\ref{sec:adaptive} studies reconstruction from few
twists, with the technical arguments deferred to
Appendices~\ref{app:fibres} and~\ref{app:twists}.
Section~\ref{sec:nonprime} constructs counterexamples over
nonprime fields, and Section~\ref{sec:applications} presents
further arithmetic and representation-theoretic applications.

\section{From Gauss sums to digit-sum profiles}\label{sec:digit-ideals}
In this section we work over $\F_{p^m}$ for an arbitrary positive
integer $m$. We replace the equality of algebraic-number ideals by
an equality of integer-valued functions. We begin with the elementary
arithmetic of character exponents, before invoking Stickelberger's
formula.

\subsection*{The character--exponent dictionary}
Put $K=\F_{p^m}$, $M=p^m-1$ and $C=M/(p-1)$. For a positive
integer $r$ write $U_r=(\Z/r\Z)^\times$, with $U_1$ the trivial group.
The multiplicative group $K^\times$ is cyclic of order $M$. Its character group is also cyclic
of order $M$. Fix a Teichm\"uller character $\omega$, a generator of
this character group (the compatible prime is specified below).
Every character is uniquely of the form
\[
 \chi_a=\omega^{-a},\qquad 0\le a<M.
\]
In particular, $\chi_a$ has order $M/\gcd(a,M)$. Here $a=0$ represents
the trivial character. If a character has exact order $r>1$, its
exponent can be written as $a=(M/r)b$ with $b\in U_r$.

Choose a prime of $\mathcal L_m=\Q(\zeta_M,\zeta_p)$ above $p$ and identify the reductions of the $M$th roots of unity with $K^\times$ (they are distinct since $p\nmid M$). The Teichm\"uller character is the multiplicative lift of this identification. This fixes the sign and indexing convention in Stickelberger's formula.

There are two operations on characters central to this paper.
The first is Frobenius: $\chi_a(x^p)=\chi_{pa}(x)$. The second is a
norm twist. Since $N_{K/\F_p}(x)=x^C$, every norm lift belongs to the
unique subgroup of order $p-1$, generated by $\omega^{-C}$.
Thus the correspondence between characters and exponents gives
\[
\begin{array}{c|c}
 \text{operation on characters} & \text{operation on exponents modulo }M\\[2pt]\hline
 \text{Frobenius} & a\mapsto pa\\[2pt]
 \text{norm twist} & a\mapsto a+tC,\quad 0\le t<p-1\\[2pt]
 \text{raising to a unit power }u & a\mapsto ua,\quad u\in U_M
\end{array}
\]
These operations have different roles: Frobenius specifies the
ambiguity we cannot remove; a norm twist is a measurement choice;
and unit powers index the conjugates used to compare ideals.

\subsection{Digit rotations and multipliers}

Write $\varphi$ for Euler's totient function and $v_\ell(k)$ for the
exponent of a prime $\ell$ in a positive integer $k$. The order of a unit $p$ modulo $r$ is denoted by $\ord_r(p)$.

For a positive integer $r$ coprime to $p$, write
$[x]_r$ for the least nonnegative residue modulo $r$, and let $s_p(x)$
be the sum of the base-$p$ digits of a nonnegative integer $x$.
For $r\mid p^m-1$ define
\[
 w_{m,p,r}(u)=s_p\left(\frac{p^m-1}{r}[u]_r\right),\qquad u\in U_r.
\]
For $r>1$ and $h=\ord_r(p)$, put $w_{p,r}=w_{h,p,r}$ and
\[
 H_{p,r}=\langle p\bmod r\rangle,\qquad
 T_{p,r}=\{g\in U_r:w_{p,r}(gu)=w_{p,r}(u)\ \text{for all }u\in U_r\}.
\]
Multiplication by $p$ permutes the digits cyclically, so $H_{p,r}\subseteq T_{p,r}$.
For a finite abelian group $A$, write $\widehat A$ for its complex
character group. A character of $U_r$ is also viewed as a Dirichlet
character modulo $r$ by extending it by zero to nonunits.
The trivial (principal) character is denoted by $1$.

The problem is to exclude symmetries in $T_{p,r}$ beyond the known Frobenius symmetries $H_{p,r}$. The following identity replaces the digit sum by a linear sum of least residues, making Fourier analysis possible.

The following standard residue-sum identity is recorded, in fractional-part
form, in \cite[Lemma~2.6]{MomiharaRelative}. We give the short digit-rotation
proof in the notation used below.

\begin{lemma}\label{lem:digit}
For $r>1$ dividing $p^m-1$ and $u\in U_r$,
\begin{equation}\label{eq:digit}
 w_{m,p,r}(u)=\frac{p-1}{r}\sum_{j=0}^{m-1}[p^ju]_r.
\end{equation}
\end{lemma}
\begin{proof}
Put $M=p^m-1$ and $C=M/(p-1)$. Write
$a=\sum_{i=0}^{m-1}a_i p^i$ with $0\le a<M$. Multiplication by $p$
modulo $M$ rotates this digit word, because $p^m\equiv1\pmod M$.

\proofstep{Sum the cyclic rotations}
In the sum of all $m$ rotations, each digit $a_i$ occurs once in each
of the $m$ positions. Its total contribution is $a_i C$. Hence
\begin{equation}\label{eq:orbit-sum}
 \sum_{j=0}^{m-1}[p^ja]_M=C\sum_{i=0}^{m-1}a_i=C s_p(a),
 \qquad
 s_p(a)=\frac1C\sum_{j=0}^{m-1}[p^ja]_M.
\end{equation}
\proofstep{Pass to modulus $r$}
Take $a=(M/r)[u]_r$. Since $r\mid M$,
\[
 [p^ja]_M=\frac Mr[p^ju]_r.
\]
Substituting into \eqref{eq:orbit-sum} and using $M/C=p-1$
gives \eqref{eq:digit}.
\end{proof}

In particular, if $h=\ord_r(p)$ divides $m$, the residue sequence
in Lemma~\ref{lem:digit} repeats its length-$h$ period $m/h$ times.
Consequently
\begin{equation}\label{eq:period-scaling}
 w_{m,p,r}=(m/h)w_{p,r}.
\end{equation}
The multiplier stabilizer is therefore independent of the chosen
multiple of the minimal extension degree.

For example, if $p=m=3$, $r=13$, $u=2$, the ternary word of $(26/13)u=4$ is $011$. Its rotations represent $4,12,10$, and the residue orbit modulo $13$ is $2,6,5$. Both sides of \eqref{eq:digit} equal $2$ (the residue sum is $(2/13)(2+6+5)$).

\subsection{Principal ideals as integer-valued profiles}

For Gauss sums over $\F_{p^m}$ we use the common field $\mathcal L_m=\Q(\zeta_{p^m-1},\zeta_p)$
and write $I(\chi)=G(\chi)\mathcal O_{\mathcal L_m}$, with $m$ understood.
Equality of ideals in any subfield of $\mathcal L_m$ is equivalent to equality
of their extensions to $\mathcal L_m$: extension of nonzero ideals is injective,
as is seen by comparing the valuations at primes above each prime of
the subfield.

For nontrivial $\chi$, the identity $G(\chi)\overline{G(\chi)}=p^m$ shows that only primes above $p$ can divide $I(\chi)$. With a compatible prime $\mathfrak P$, the valuations of the Galois conjugates record all these primes, since $v_{\mathfrak P}(\sigma(G(\chi)))=v_{\sigma^{-1}\mathfrak P}(G(\chi))$. The extension $\Q(\zeta_M)$ is unramified at $p$, and adjoining $\zeta_p$ has ramification index $p-1$, giving the normalization $v(p)=p-1$. For $M>1$ the primes above $p$ are indexed by $U_M/\langle p\rangle$, where $\ord_M(p)=m$; we use the full group to avoid choosing representatives. When $M=1$ there is only the trivial character.

\begin{lemma}\label{lem:stick}
Let $r>1$ be a divisor of $p^m-1$, and let $\chi$ have exact order
$r$ on $\F_{p^m}^\times$. Set $L_r=\Q(\zeta_r,\zeta_p)$ and
$J_r(\chi)=G(\chi)\mathcal O_{L_r}$. Identify $U_r$ with
$\Gal(L_r/\Q(\zeta_p))$ by the automorphisms $\sigma_g$ sending
$\zeta_r$ to $\zeta_r^g$ and fixing $\zeta_p$. Then
\[
 \{g\in U_r:\sigma_g(J_r(\chi))=J_r(\chi)\}=T_{p,r}.
\]
In particular, if $T_{p,r}=H_{p,r}$, both the ideal and the Gauss sum
have stabilizer $H_{p,r}$ in this group.
\end{lemma}
\begin{proof}
Put $M=p^m-1$ and $d=M/r$. We identify ideal equality with equality
of valuations, then use Stickelberger's formula to evaluate them.

\proofstep{A valuation at a chosen prime}
Fix a Teichm\"uller character $\omega$ and a prime over $p$ in
$\mathcal L_m$ compatible with it. Normalize its valuation $v$ by
$v(p)=p-1$. Stickelberger's formula (see
\cite[Lemma~2.6]{Adrian2026}, or \cite{HasseDavenport}) gives
\begin{equation}\label{eq:stickelberger}
 v(G(\omega^{-a}))=s_p(a)\qquad(0\le a<M).
\end{equation}
For $a=0$ this also follows from $G(1)=-1$.

\proofstep{Obtain the other valuations by conjugation}
Since $\chi$ has order $r$, write $\chi=\omega^{-du}$ with $u\in U_r$.
The automorphism $\sigma_b$ fixes the additive roots of unity, so
\[
 \sigma_b(G(\chi))=G(\chi^b)=G(\omega^{-d[ub]_r})
 \qquad(b\in U_r).
\]
The automorphisms of $\mathcal L_m$ fixing $\Q(\zeta_p)$ act transitively
on its primes above $p$, since $\Q(\zeta_p)$ has only one such prime.
Their restrictions onto $U_r$ are surjective. Thus, by applying
\eqref{eq:stickelberger} to these conjugates, we obtain all valuations
at primes above $p$.

\proofstep{Compare the two ideals}
For nontrivial $\theta$ the identity
$G(\theta)\overline{G(\theta)}=p^m$ shows that its ideal is supported
only at primes above $p$. The trivial Gauss sum generates the unit
ideal. Hence $\sigma_g(J_r(\chi))=J_r(\chi)$ if and only if
\[
 s_p(d[gub]_r)=s_p(d[ub]_r)\qquad(b\in U_r).
\]
We may make this comparison in $\mathcal L_m$ by injectivity of ideal
extension. As $ub$ ranges through $U_r$, the displayed condition says
exactly that $w_{m,p,r}$ is invariant under $g$.
By \eqref{eq:period-scaling}, this is equivalent to $g\in T_{p,r}$.

Finally, the value stabilizer contains $H_{p,r}$ by Frobenius
invariance and is contained in the ideal stabilizer. Thus if
$T_{p,r}=H_{p,r}$, both stabilizers are $H_{p,r}$.
\end{proof}

Formula \eqref{eq:stickelberger} also gives an integer criterion for
comparing ideals, including those of characters of even order. Put $M=p^m-1$ and use the same Teichm\"uller
normalization. For $0\le a,b<M$ one has
\begin{equation}\label{eq:common-profile}
 I(\omega^{-a})=I(\omega^{-b})
 \quad\Longleftrightarrow\quad
 s_p([ua]_M)=s_p([ub]_M)\quad\text{for every }u\in U_M.
\end{equation}
Indeed, the same conjugate-prime argument applies directly in $\mathcal L_m$.
The case $a=0$ or $b=0$ uses the unit ideal of the trivial character.
The digit-sum condition here is the valuation part of the
value-equality criterion in \cite[Proposition~2.9]{Adrian2026}.
In contrast to that criterion, ideal equality requires no additional
congruence condition. The subsequent rigidity and order-separation
arguments use only these valuation data.

A single valuation need not determine the ideal. For $p=m=3$, the exponents $2$ and $4$ modulo $26$ have digit sums $2$ at the chosen prime, but the unit multiplier $5$ gives $s_3(10)=2$ and $s_3(20)=4$. Their complete profiles are different.

For the rest of the paper we write $F_\chi$ for the \emph{ideal
profile} of a character $\chi=\omega^{-a}$ on $\F_{p^m}^\times$:
\[
 F_\chi(u)=s_p([ua]_M),\qquad u\in U_M,\quad M=p^m-1.
\]
Thus \eqref{eq:common-profile} says that equality of principal
ideals is equivalent to equality of these functions. A norm twist
from $\F_p^\times$ adds $tC$ to the exponent $a$ modulo $M$,
where $C=M/(p-1)$ and $0\le t<p-1$.

For an exponent $a=(M/r)b$ of exact order $r>1$, with $b\in U_r$, the identity $[(M/r)x]_M=(M/r)[x]_r$ gives
\[
 F_{\chi_a}(u)=w_{m,p,r}([bu]_r)
   =\frac{m}{\ord_r(p)}w_{p,r}([bu]_r).
\]
Thus the unknown order $r$ determines the quotient and the basic function, while $b$ shifts that function. We must both identify its stabilizer (Section~\ref{sec:fourier}) and distinguish profiles of different orders (Section~\ref{sec:converse}).

\begin{example}[The binary cubic case]\label{ex:binary-cubic}
For $p=2$ and $m=3$, the two nontrivial Frobenius orbits of
exponents modulo $7$ are $\{1,2,4\}$ and $\{3,5,6\}$. Their
three-digit binary words have digit sums $1$ and $2$, respectively.
At the chosen prime above $2$, the valuations of the corresponding
Gauss sums are therefore different. Since $\F_2^\times$ has only
the trivial character, no nontrivial norm twist is available or
needed. In this example, the digit sum at one prime already suffices;
for general orders we use the full function $F_\chi$.
\end{example}

Nor can one always twist to full order. For $p=3$, $m=5$, the available shifts modulo $242$ are $0$ and $121$. The exponent $11$ has order $22$, and its other twist, of exponent $132$, has order $11$. Neither reaches full order.

\section{A rigidity theorem for digit sums}\label{sec:fourier}
We seek conditions under which $T_{p,r}=H_{p,r}$. Fourier analysis expresses the stabilizer as the common kernel of a family of Dirichlet characters on $U_r$; the task is to show that this family separates points of $U_r/H_{p,r}$. Here $\lambda$ denotes a Fourier character on the unit group, whereas $\chi$ denotes a multiplicative character of the finite field.

\subsection{Fourier coefficients and nonvanishing}
Recall that a Dirichlet character modulo $r$ is \emph{even} or
\emph{odd} according as its value at $-1$ is $1$ or $-1$. Its
conductor is the smallest divisor $f$ of $r$ through which the
character on $U_r$ factors. It is primitive if $f=r$.
A faithful character of a group has trivial kernel. Parity controls nonvanishing, the conductor controls order detection, and the kernel controls the symmetries detected by a character.

For example, when $p=2,r=7$, the quadratic character $\lambda$ is $1$ on $\langle2\rangle$ and $-1$ on its other coset. The binary cubic example gives $\sum_{u\in U_7}w_{2,7}(u)\lambda(u)=-3$. A shift by $g$ multiplies this coefficient by $\lambda(g)^{-1}$, so any stabilizer must lie in $\ker\lambda=\langle2\rangle$. In general, the residue-sum identity makes the Fourier coefficients accessible through Dirichlet $L$-values.

\begin{proposition}\label{prop:p-ary}
Let $m\ge1$ and $r>1$ with $r\mid p^m-1$.
For every nonprincipal Dirichlet character $\lambda$ modulo $r$ satisfying
$\lambda(p)=1$, one has
\begin{equation}\label{eq:fourier}
 \sum_{u\in U_r}w_{m,p,r}(u)\lambda(u)=-m(p-1)L(0,\lambda).
\end{equation}
If $\lambda(p)\ne1$, this Fourier coefficient is zero.
\end{proposition}
\begin{proof}
Using Lemma~\ref{lem:digit} and changing variables $v=p^ju$ in $U_r$,
we obtain
\[
 \sum_{u\in U_r}w_{m,p,r}(u)\lambda(u)
 =\frac{p-1}{r}\sum_{j=0}^{m-1}\lambda(p)^{-j}
 \sum_{v\in U_r}[v]_r\lambda(v).
\]
Since $p^m\equiv1\pmod r$, we have $\lambda(p)^m=1$. Thus
\[
 \sum_{j=0}^{m-1}\lambda(p)^{-j}=
 \begin{cases}m,&\lambda(p)=1,\\0,&\lambda(p)\ne1.\end{cases}
\]
This is the Fourier expression of the known Frobenius symmetry.
In the first case apply the classical identity
$L(0,\lambda)=-r^{-1}\sum_{v=1}^r v\lambda(v)$ for a nonprincipal
Dirichlet character. One way to see its origin is to group the
Dirichlet series by residues:
\[
 L(s,\lambda)=r^{-s}\sum_{v=1}^r\lambda(v)\zeta(s,v/r),
\]
where $\zeta(s,x)$ is the Hurwitz zeta function. At $s=0$,
$\zeta(0,x)=1/2-x$, and the constant term cancels because
$\sum_{v=1}^r\lambda(v)=0$. Substitution gives \eqref{eq:fourier}.
No estimate for a complex Gauss sum is used.
\end{proof}

\begin{lemma}\label{lem:nonvanish}
Let $\lambda$ be an odd Dirichlet character modulo an integer $r>1$.
If the conductor $f_\lambda$ has the same set of prime divisors as $r$,
then $L(0,\lambda)\neq0$.
\end{lemma}
\begin{proof}
Let $\lambda_0$ be the primitive character inducing $\lambda$, with
conductor $f_\lambda$. Since $f_\lambda$ and $r$ have the same prime
divisors, both characters vanish on exactly the same nonunits. Their
extensions to the integers coincide. Thus
\[
 L(s,\lambda)=L(s,\lambda_0).
\]
The primitive character $\lambda_0$ is odd. Its functional equation,
together with the classical nonvanishing
$L(1,\overline{\lambda}_0)\ne0$, gives $L(0,\lambda_0)\ne0$;
see, e.g., \cite{Davenport,Washington}. This proves the assertion.
\end{proof}

The following proposition is the multiplier-stabilizer formulation
of Momihara's coset-constancy criterion \cite[Proposition~3.5]{Momihara},
which extends the pure Gauss-sum criterion of Aoki
\cite[Proposition~3.1]{Aoki2004}. We include the short Fourier proof
for completeness. A related character-theoretic treatment of balanced
subgroups, using half-interval rather than least-residue sums, appears
in \cite{PomeranceUlmer}. If $\lambda_0$ induces $\lambda$, then
\[
 L(0,\lambda)=L(0,\lambda_0)
 \prod_{\substack{\ell\mid r\\\ell\nmid f_\lambda}}
 \bigl(1-\lambda_0(\ell)\bigr).
\]
For a nonprincipal $\lambda$, the primitive inducing character has zero $L$-value at zero if it is even and a nonzero value if it is odd. Thus in the odd case only omitted Euler factors can cause vanishing. An increase in the exponent of an existing prime introduces no new Euler factor, whereas adjoining a new prime $\ell$ may introduce $1-\lambda_0(\ell)$. For example $L(0,\kappa_3)=1/3$ for the quadratic character modulo $3$, but its induction to modulus $21$ has value zero since $\kappa_3(7)=1$. By contrast $L(0,\kappa_7)=1$ and its induction to $21$ has value $2$ because $\kappa_7(3)=-1$.

\begin{proposition}\label{thm:exact-p-spectral}
For any $r>1$ coprime to $p$,
\begin{equation}\label{eq:exact-p-spectral}
 T_{p,r}=\bigcap_{\substack{\lambda\bmod r,\ \lambda\ne1,\ \lambda(p)=1\\L(0,\lambda)\ne0}}
 \ker(\lambda),
\end{equation}
where the empty intersection is understood to be $U_r$.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:p-ary} with $m=\ord_r(p)$. The function
$w_{p,r}$ descends to the quotient $U_r/H_{p,r}$.

Write its Fourier coefficients with the convention of
\eqref{eq:fourier}. For any character $\lambda$ of the quotient, the
coefficient of $u\mapsto w_{p,r}(gu)$ is $\lambda(g)^{-1}$ times the
coefficient of $w_{p,r}$. Fourier inversion gives equality of the
two functions exactly when
\[
 \lambda(g)=1
 \quad\text{for every $\lambda$ with nonzero coefficient}.
\]
The principal coefficient imposes no restriction. For the other
characters, Proposition~\ref{prop:p-ary} identifies nonzero
coefficients with the condition $L(0,\lambda)\ne0$. This gives
\eqref{eq:exact-p-spectral}.
\end{proof}

Call a nonprincipal character $\lambda$ of $U_r/H_{p,r}$
\emph{active} if $L(0,\lambda)\ne0$, viewing it as a Dirichlet
character modulo $r$. Call a character \emph{full-support} if its
component at each prime-power factor of $r$ is nonprincipal. By
Lemma~\ref{lem:nonvanish}, every odd full-support character of this
quotient is active. In particular, to prove rigidity it suffices to
show that such characters generate the dual of the quotient.

If $A=U_r/H_{p,r}$ and $V$ is the subgroup generated by the active characters in $\widehat A$, the stabilizer on $A$ is $V^\perp$. By finite-group duality, $|V^\perp|=[\widehat A:V]$. Hence the active characters need not exhaust the dual; it suffices that they generate it. This observation also gives the fibre counts in Appendix~\ref{app:fibres}.

\subsection{The local choice lemma and the rigidity theorem}

Every nonprincipal even character has zero $L$-value at zero. To detect an even character $\beta$ indirectly, we will write it as the quotient of two active odd characters, $\lambda\beta$ and $\lambda$. The difficulty is to arrange both parity and triviality at $p$ while avoiding principal components. The next lemma uses the elementary observation that if $S,T\subseteq B$ satisfy $|S|+|T|>|B|$ for a finite group $B$, then $ST=B$: for every $b\in B$, the sets $S$ and $bT^{-1}$ intersect.

\begin{lemma}\label{lem:two-coordinate}
Let $h\ge3$ be odd, let $r=\prod_{i=1}^s\ell_i^{e_i}$ be odd, and assume
$\ord_{\ell_i^{e_i}}(p)=h$ for every $i$.  Suppose $s\ge2$. Given any character
$\beta\in\widehat{U_r}$ and any prescribed pair
$(z,\varepsilon)\in\mu_h\times\{\pm1\}$, there is a character $\lambda\bmod r$ satisfying
\[
\lambda(p)=z,\quad \lambda(-1)=\varepsilon,
\quad \lambda_i\ne1,\quad (\lambda\beta)_i\ne1
\quad(1\le i\le s),
\]
where the subscript denotes the component in
$\widehat{(\Z/\ell_i^{e_i}\Z)^\times}$.
\end{lemma}
\begin{proof}
By the Chinese remainder theorem, we can choose each local character
independently. There are only two forbidden choices at each coordinate:
$1$ and $\beta_i^{-1}$. The remaining constraints concern the products
of the values at $p$ and $-1$.

\proofstep{Possible local evaluations}
Write $A_i=(\Z/\ell_i^{e_i}\Z)^\times$ and
$B=\mu_h\times\{\pm1\}$, where $\mu_h$ denotes the group of complex
$h$th roots of unity. In $A_i$, the elements $p$ and $-1$ have coprime
orders $h$ and $2$. They generate a subgroup isomorphic to $C_h\times C_2$.
Every character of this subgroup extends to $A_i$. Consequently
\[
 E_i:\widehat A_i\longrightarrow B,
 \qquad E_i(\theta)=(\theta(p),\theta(-1))
\]
is surjective.

\proofstep{Remove the forbidden choices}
Let
\[
 S_i=E_i\bigl(\widehat A_i\setminus\{1,\beta_i^{-1}\}\bigr).
\]
Deleting at most two characters can remove at most two values from
this surjective image. Since $|B|=2h$, we obtain
\[
 |S_i|\ge 2h-2>\tfrac12|B|.
\]
In particular, each coordinate still has permitted choices.

\proofstep{Use the last two coordinates to meet the target}
Choose permitted local characters $\lambda_i$ for $1\le i\le s-2$.
For $s=2$ there are no such choices to make. The value still to be
realized is
\[
 b=(z,\varepsilon)\left(\prod_{i=1}^{s-2}E_i(\lambda_i)\right)^{-1}.
\]
Because
\[
 |S_{s-1}|+|bS_s^{-1}|\ge4h-4>2h=|B|,
\]
there is an element in $S_{s-1}\cap bS_s^{-1}$. Equivalently, there
are $x\in S_{s-1}$ and $y\in S_s$ with $xy=b$. Choose permitted local
characters realizing these two values.

The product $\lambda=\prod_i\lambda_i$ then has the desired evaluations
at $p$ and $-1$. No local component of $\lambda$ or $\lambda\beta$ is
principal, by the definition of the permitted choices.
\end{proof}

\readinghead{Proof strategy for the rigidity theorem}
We already know the inclusion $H_{p,r}\subseteq T_{p,r}$. To obtain
the reverse inclusion, we test an arbitrary $g\in T_{p,r}$ against
the characters of the Frobenius quotient. If $r$ is a prime power,
a single faithful odd character is enough. If $r$ has several prime
factors, the local choice lemma supplies pairs of active odd
characters whose quotients detect all even characters. One additional
odd character then detects the other parity class. The final step
in either case is finite-group duality.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:uniform-pary}
Let $p$ be any prime, let $h\ge3$ be odd, and let $r>1$ be an odd integer
coprime to $p$.  If
\begin{equation}\label{eq:uniform-local-order}
\ord_{\ell^e}(p)=h\qquad\text{for every prime power }\ell^e\parallel r,
\end{equation}
then
\begin{equation}\label{eq:uniform-rigidity}
T_{p,r}=\langle p\bmod r\rangle.
\end{equation}
For every positive multiple $m$ of $h$, the same multiplier group is the
stabilizer of $u\mapsto s_p((p^m-1)[u]_r/r)$.
\end{theorem}
\begin{proof}
Put $H=\langle p\rangle$ and $X=\widehat{U_r/H}$. We know that
$H\subseteq T_{p,r}$ from digit rotation. By
Proposition~\ref{thm:exact-p-spectral}, it suffices to show that the
active characters generate $X$.

\proofstep{A prime-power modulus}
Suppose $r$ is a prime power. Then $U_r/H$ is cyclic of even order,
because $H$ has odd order $h$. A faithful character $\lambda$ of
this quotient is odd: the class of $-1$ is its unique involution, and
$\lambda(-1)=-1$. Since $\lambda$ is nonprincipal, its conductor
contains the sole prime dividing $r$.

Lemma~\ref{lem:nonvanish} gives $L(0,\lambda)\ne0$. The kernel of
$\lambda$ in $U_r$ is exactly $H$. The Fourier criterion therefore
forces $T_{p,r}=H$.

\proofstep{A modulus with at least two prime factors}
Suppose now that $r$ has at least two distinct prime factors. Fix
$g\in T_{p,r}$. We first show that every even character of $X$ takes
the value $1$ at $g$.

Let $\beta\in X$ be even. Apply Lemma~\ref{lem:two-coordinate} with
target $(1,-1)$. We obtain $\lambda$ such that
\[
 \lambda(p)=1,\qquad \lambda(-1)=-1,
\]
and both $\lambda$ and $\lambda\beta$ are nonprincipal at every
local factor. Both are odd, since $\beta$ is even. By
Lemma~\ref{lem:nonvanish}, both are active. The Fourier criterion yields
\[
 \lambda(g)=1,\qquad (\lambda\beta)(g)=1.
\]
Dividing these two equalities gives $\beta(g)=1$.

\proofstep{Detect the remaining parity}
Taking $\beta=1$ in the same construction gives an odd active
character $\lambda_0$ with $\lambda_0(g)=1$. Every odd character
$\gamma\in X$ can be written as $\gamma=\lambda_0\beta$ with
$\beta$ even. Thus every character of $X$, of either parity, takes
the value $1$ at $g$.

Characters of a finite abelian group separate its elements. Applied
to $U_r/H$, this implies that $gH$ is the identity, i.e., $g\in H$.
Consequently $T_{p,r}=H$. The assertion for a multiple $m$ of $h$
follows from \eqref{eq:period-scaling}, since the hypotheses imply
$\ord_r(p)=h$.
\end{proof}

\readinghead{A composite-modulus example: $p=11$, $r=133$}
Here $133=7\cdot19$, and $11$ has order $3$ modulo both $7$ and
$19$. We can see the mechanism of Theorem~\ref{thm:uniform-pary}
without any abstract existence argument.

The numbers $3$ modulo $7$ and $2$ modulo $19$ generate the
respective unit groups. By the Chinese remainder theorem a unit is
described by a pair $(x,y)\in(\Z/6\Z)\times(\Z/18\Z)$:
\[
 u\equiv3^x\pmod7,\qquad u\equiv2^y\pmod{19}.
\]
Its Dirichlet characters are indexed by $(i,j)$ modulo $(6,18)$,
with value $\zeta_6^{ix}\zeta_{18}^{jy}$. Since $11\equiv3^4\pmod7$
and $11\equiv2^{12}\pmod{19}$, a character is trivial at $11$
exactly when $i+j\equiv0\pmod3$. Since $-1$ is represented by
$(3,9)$, the character is odd exactly when $i+j$ is odd.

Consider the two characters indexed by $(1,2)$ and $(2,1)$.
Both are odd, trivial at $11$, and nonprincipal in both local
components. Their $L$-values at zero are therefore nonzero. The first
character has order $18$. The second cannot belong to the cyclic
subgroup generated by the first: every multiple of $(1,2)$ has an
even second coordinate modulo $18$, whereas $(2,1)$ does not.
The group they generate has at least $36$ elements. But the whole
dual of the Frobenius quotient has order
\[
 \frac{\varphi(133)}{3}=\frac{6\cdot18}{3}=36.
\]
Thus the two active characters already generate that dual.
The Fourier criterion implies
\[
 T_{11,133}=\langle11\bmod133\rangle=\{1,11,121\}.
\]
For a direct arithmetic check, $11^3-1=1330$ and the function in
question is $u\mapsto s_{11}(10[u]_{133})$. Checking its $108$ unit
multipliers gives exactly the same stabilizer. The proof, however,
requires only two active modes, not a search through all multipliers.

The same example illustrates the even-character step. The even mode $\beta$ of index $(1,5)$ is trivial at $11$ but has zero Fourier coefficient. Taking $\lambda$ of index $(1,2)$ gives $\lambda\beta$ of index $(2,7)$; both are active odd characters. The two constraints $\lambda(g)=(\lambda\beta)(g)=1$ imply $\beta(g)=1$, despite the vanishing of its own coefficient.

\subsection{Primitive Fourier characters}
The preceding proof requires only full support, not primitivity.
For comparing exact character orders, however, we need some
characters whose conductor is the entire modulus.

The reason for this new requirement is as follows. An ideal profile
for an order-$r$ character depends only on a unit modulo $r$. Hence
its Fourier coefficients at characters of conductor not dividing $r$
vanish. If one coefficient with conductor exactly $r$ is nonzero,
any other character with the same profile must have order divisible
by $r$. This is a different use of Fourier analysis: it detects the
order, not just the multiplier within a fixed order. The precise
comparison is established in Section~\ref{sec:converse}.

\begin{lemma}\label{lem:primitive-witness}
Suppose $r>1$ is odd and for every $\ell^e\parallel r$ one has
$\ord_\ell(p)=\ord_{\ell^e}(p)=h$, where $h\ge3$ is odd.
There is a primitive odd character $\lambda$ modulo $r$ with $\lambda(p)=1$.
There is also a primitive even such character unless $r=2h+1$ is prime.
\end{lemma}
\begin{proof}
\proofstep{One prime-power factor}
For a prime power $r=\ell^e$, the quotient $U_r/\langle p\rangle$
is cyclic of even order $b=\varphi(r)/h$. A faithful character of this
quotient is odd. It is primitive: for $e=1$ it is nonprincipal, and
for $e>1$ the kernel of reduction to $U_{\ell^{e-1}}$ has order $\ell$,
which is coprime to $h$. If $b>2$, its square is nonprincipal and even,
and is still primitive: when $e>1$ squaring a nontrivial character
on the order-$\ell$ kernel remains nontrivial since $\ell$ is odd.
The case $b=2$ forces
$e=1$ (since $h\mid\ell-1$), so $r=2h+1$ is prime; here the only even
character trivial on $p$ is principal.

\proofstep{At least two prime factors}
For $s\ge2$ local factors choose nonidentity $h$th roots $z_i$
with $\prod_i z_i=1$: use inverse pairs and, for odd $s$, one triple
$(z,z,z^{-2})$ with $z$ of order $h$. Choose signs $\varepsilon_i$
with any prescribed product. On each $U_{\ell_i^{e_i}}$ we can prescribe
$\lambda_i(p)=z_i$ and $\lambda_i(-1)=\varepsilon_i$, by character
extension from $\langle p,-1\rangle$. If $e_i>1$, also prescribe a
nontrivial character on the order-$\ell_i$ reduction kernel, which
intersects $\langle p,-1\rangle$ trivially because $h\mid\ell_i-1$.
These prescriptions extend simultaneously. The local character is
primitive: at exponent one it is nonprincipal since $z_i\ne1$, and
at higher exponent it detects the last reduction kernel. Their product
is primitive, trivial on $p$, and has the desired parity.
\end{proof}

Full support and primitivity are distinct: for $p=3,r=121$, the quadratic character modulo $11$ is active upon inflation, but is trivial at $12=1+11$. A faithful character of $U_{121}/\langle3\rangle$ detects this order-$11$ element and has conductor $121$. Such primitive witnesses will distinguish exact orders.

\section{Proof of the ideal-theoretic converse}\label{sec:converse}
We now prove Theorem~\ref{thm:intro-p}. The cases $n=2,3$ use only
the orbit-sum identity; for larger prime degree the main task is to
combine the rigidity theorem with separation of different orders.
Throughout the section $K=\F_{p^n}$ and $N=N_{K/\F_p}$, unless a
general extension degree $m$ is specified.

\subsection{Degrees two and three}
In degrees two and three we can use the orbit-sum identity
\eqref{eq:orbit-sum} alone. This gives an alternative to the cyclic
carry method in \cite[Lemmas~4.10--4.11]{NienZhang}, without information
from unit congruences or other primes above $p$.

\begin{lemma}\label{lem:low-degree}
Let $n\in\{2,3\}$, $M=p^n-1$, and $C=M/(p-1)$. For $0\le a,b<M$,
if
\[
 s_p([a+tC]_M)=s_p([b+tC]_M)\qquad(0\le t<p-1),
\]
then $b\equiv p^j a\pmod M$ for some $0\le j<n$.
The converse holds as well.
\end{lemma}
\begin{proof}
Put $W_a(t)=s_p([a+tC]_M)$, and extend it periodically by
$W_a(p-1)=W_a(0)$. We recover the cyclic digit word of $a$ from the
values of $W_a$. A zero entry immediately determines $a$, since
$a\equiv-tC\pmod M$. Otherwise the base-$p$ digits of $a$ are not all equal.

\proofstep{Recover a quotient multiset from first differences}
For $0\le j<n$, decompose the cyclic rotations of $a$ as
\[
 b_j=[p^ja]_M=k_jC+\rho_j,
 \qquad 0\le\rho_j<C,\quad 0\le k_j\le p-2.
\]
Since $p^jC\equiv C\pmod M$, the orbit-sum identity gives
\[
 W_a(t)=\frac1C\sum_{j=0}^{n-1}[b_j+tC]_M.
\]
When $t$ increases by one, each summand increases by $C$, unless
it wraps around $M=(p-1)C$. This happens exactly for those $j$ for
which $k_j=p-2-t$. At such an index, the increment is $C-M$ rather
than $C$. Therefore
\[
 W_a(t+1)-W_a(t)=n-(p-1)\#\{j:k_j=p-2-t\},
 \qquad 0\le t\le p-2.
\]
As $t$ runs through this range, each possible value of $k_j$ occurs
in the counting expression. Thus the data determine the multiset
$\{k_j:0\le j<n\}$, including multiplicities.

\proofstep{Recover the individual digits}
The integer $xC$ has all $n$ base-$p$ digits equal to $x$. Consider
a cyclic rotation of $a$ whose leading digit is $x$. Lexicographic
comparison with the word for $xC$ shows on which side of $xC$ the
rotation lies. More explicitly, its value $b_j$ is bounded by
$x p^{n-1}\le b_j<(x+1)p^{n-1}$. Since
$C=p^{n-1}+\cdots+1$, the bounds
\[
 (x-1)C<x p^{n-1},\qquad
 (x+1)p^{n-1}<(x+1)C
\]
hold for $0\le x<p$ (the first follows from
$(x-1)(p^{n-2}+\cdots+1)<p^{n-1}$).
Thus the quotient can only be $x-1$ or $x$; when $x=0$ only $x$ is
possible. As the word is not constant, it is not equal to $xC$.
Its quotient is $x$ if the first subsequent digit different from
$x$ is larger than $x$, and $x-1$ otherwise.

Since the word is not constant, a rotation beginning with a smallest
digit has quotient equal to that digit, and a rotation beginning
with a largest digit has quotient one less than that digit. Hence
\[
 \min_i a_i=\min_j k_j,\qquad
 \max_i a_i=1+\max_j k_j,
\]
where $a_i$ are the digits of $a$. Their sum is $W_a(0)$.
For two or three digits these data determine the entire digit multiset.

\proofstep{Recover the cyclic order}
For two digits, or three digits with a repetition, a multiset has
only one cyclic ordering. For three distinct digits $x<y<z$ there
are exactly two cyclic orders, up to rotation. Their quotient
multisets are
\[
\begin{array}{c|c}
\text{cyclic word} & \text{quotient multiset}\\[2pt]\hline
(x,y,z)&\{x,y,z-1\}\\
(x,z,y)&\{x,y-1,z-1\}.
\end{array}
\]
These multisets differ, as their sums differ by one. The recovered
quotient multiset therefore determines which cyclic order occurs.
Thus the data determine $a$ up to multiplication by powers of $p$.
Conversely, rotation by $p$ preserves $W_a(t)$ since $pC\equiv C\pmod M$.
\end{proof}

\readinghead{A cubic example} For $p=5,n=3$, the exponents $8=013_5$ and $16=031_5$ have the same digit multiset but different cyclic orders. Here $M=124$, $C=31$, and the weights at successive twists are $(4,7,6,5)$ and $(4,7,6,9)$. The cyclic first differences are $(3,-1,-1,-1)$ and $(3,-1,3,-5)$. The wrap-count formula in the proof yields the quotient multisets $\{0,1,2\}$ and $\{0,0,2\}$, distinguishing the two cyclic orders.

\subsection{The cyclotomic component}\label{sec:primitive}
For odd prime degree, the arithmetic of the cyclotomic quotient
provides a large component to which Theorem~\ref{thm:uniform-pary}
applies directly. We first distinguish characters within this
component, including those of different orders.

For an odd prime $n$, define
\[
 C_n(p)=\frac{p^n-1}{p-1}=1+p+\cdots+p^{n-1},\qquad
 c_n(p)=\gcd(n,p-1),\qquad D_n(p)=\frac{C_n(p)}{c_n(p)}.
\]
The integer $C_n(p)$ is odd. The identity
$\gcd(C_n(p),p-1)=c_n(p)$ follows by reducing the sum modulo $p-1$.
If $n\mid p-1$, then $v_n(p^n-1)=v_n(p-1)+1$ by the
lifting-the-exponent formula, so $v_n(C_n(p))=1$.
Consequently
\begin{equation}\label{eq:D-coprime}
 \gcd(D_n(p),p-1)=1.
\end{equation}
Every prime $\ell\mid D_n(p)$ divides $p^n-1$ but not $p-1$;
since $n$ is prime, $\ord_\ell(p)=n$. For every prime power
$\ell^e\mid D_n(p)$ its order divides $n$ and is a multiple of
$\ord_\ell(p)$, hence $\ord_{\ell^e}(p)=n$.

In particular, a prime $\ell$ dividing $D_n(p)$ satisfies
$\ell\equiv1\pmod{2n}$: it is odd, and $n\mid\ell-1$ by the order
condition. The prime $n$ itself cannot divide $D_n(p)$. If
$n\mid p-1$, it was removed once and only once from $C_n(p)$;
otherwise it cannot divide $C_n(p)$ by the same order condition.
These observations explain both the uniform local orders and the
restriction on the small exceptional primes in the later arguments.

The next comparison uses the reduction kernels of unit groups; it is
an ideal-theoretic counterpart of the cyclotomic-intersection argument
for Gauss-sum values in \cite[Proposition~3.12]{Adrian2026}.

\begin{lemma}\label{lem:orders}
Let $n$ be an odd prime, and let $r,s>1$ be distinct odd divisors of
$p^n-1$. Assume $\ord_r(p)=\ord_s(p)=n$ and that for every prime
$\ell$ with $v_\ell(r)\ne v_\ell(s)$ one has $\ord_\ell(p)=n$.
Suppose the stabilizer of the principal ideal of a Gauss sum of either
exact order, in the corresponding Galois group over $\Q(\zeta_p)$,
is $\langle p\rangle$. Then no character of order $r$ has the same
Gauss-sum ideal in $\mathcal L_n$ as a character of order $s$.
\end{lemma}
\begin{proof}
Suppose that the ideals agree. We derive a contradiction by finding
an extra symmetry of one profile that does not belong to its
Frobenius subgroup.

\proofstep{A common profile yields a reduction kernel}
By \eqref{eq:common-profile}, the common profile on $U_{p^n-1}$
factors through both $U_r$ and $U_s$. Put $g=\gcd(r,s)$ and interchange
$r,s$ if necessary so that $r\nmid s$.

Every element of $\ker(U_r\to U_g)$ lifts to a unit modulo $p^n-1$
that is $1$ modulo $s$. Indeed, the prescribed residues modulo $r$
and $s$ agree modulo $g$, and the reduction map from the ambient
unit group to $U_{\operatorname{lcm}(r,s)}$ is surjective.
Such a lift preserves the second profile and hence the first. By
Lemma~\ref{lem:stick} and the stabilizer hypothesis, we have
\[
 \ker(U_r\to U_g)\subseteq\langle p\bmod r\rangle.
\]

\proofstep{Exhibit a forbidden element of the kernel}
Choose a prime $\ell$ for which $e=v_\ell(r)>f=v_\ell(s)$.
If $f=0$, the kernel contains the element that equals $-1$ modulo
$\ell^e$ and $1$ at every other local factor of $r$. This element has
order two, whereas $\langle p\bmod r\rangle$ has odd order $n$.

If $f>0$, use instead the element equal to $1+\ell^{e-1}$ modulo
$\ell^e$ and $1$ elsewhere. It has order $\ell$. Since
$\ord_\ell(p)=n$, we have $n\mid\ell-1$ and hence $\ell>n$.
Again the element cannot belong to the group of order $n$.
Both cases contradict the kernel inclusion.
\end{proof}

For instance, at $p=3,n=5$, an order-$11$ profile is invariant under the unit $133\equiv1\pmod{11}$, but for the order-$121$ exponent $2$ the profile changes from $s_3(2)=2$ to $s_3([133\cdot2]_{242})=4$. The multiplier has order $11$ modulo $121$, which the reduction-kernel argument excludes.

\begin{theorem}\label{thm:primitive-part}
Let $p$ be any prime and $n\ge3$ an odd prime.  Let $\chi_1,\chi_2$
be multiplicative characters of $\F_{p^n}^\times$ whose orders divide
$D_n(p)$.  With the canonical additive character of $\F_{p^n}$,
\begin{equation}\label{eq:primitive-gauss}
I(\chi_1)=I(\chi_2)
\quad\Longleftrightarrow\quad G(\chi_1)=G(\chi_2)
\quad\Longleftrightarrow\quad
\chi_2=\chi_1^{p^j}\text{ for some }0\le j<n.
\end{equation}
If $\chi$ is nontrivial of exact order $r\mid D_n(p)$, then
\begin{equation}\label{eq:primitive-field}
\Q(G(\chi))=\Q(\zeta_r)^{\langle\sigma_p\rangle},
\qquad [\Q(G(\chi)):\Q]=\frac{\varphi(r)}n,
\qquad \sigma_p(\zeta_r)=\zeta_r^p.
\end{equation}
\end{theorem}
\begin{proof}
For each nontrivial exact order $r\mid D_n(p)$, all local orders of $p$
are $n$. Theorem~\ref{thm:uniform-pary} and Lemma~\ref{lem:stick}
give ideal rigidity within order $r$. Since $\gcd(r,p-1)=1$, the
prime-field restriction is trivial, so the independent field-of-values formula in
Corollary~\ref{cor:general-value-field} also gives \eqref{eq:primitive-field}. Distinct nontrivial orders
are separated by Lemma~\ref{lem:orders}, and the trivial character is
isolated by its unit ideal. Thus equality of ideals forces Frobenius
conjugacy; the other two implications are immediate.
\end{proof}

\subsection{Restriction to the prime field}
A single Gauss-sum ideal determines the base-field restriction. The
same digit-sum congruence is used in the proof of
\cite[Proposition~2.9]{Adrian2026}.
\begin{lemma}\label{lem:central}
Let $m\ge1$. If $I(\chi_1)=I(\chi_2)$ for multiplicative characters of $\F_{p^m}^\times$ (with ideals in $\mathcal L_m$),
then $\chi_1|_{\F_p^\times}=\chi_2|_{\F_p^\times}$.
\end{lemma}
\begin{proof}
Write $\chi_i=\omega^{-a_i}$ with $0\le a_i<p^m-1$ in the same
Teichm\"uller normalization as in \eqref{eq:stickelberger}.
Equality of ideals gives $s_p(a_1)=s_p(a_2)$ at the chosen prime
above $p$. Since $s_p(a)\equiv a\pmod{p-1}$, we have
$a_1\equiv a_2\pmod{p-1}$. The restriction of $\omega$ to
$\F_p^\times$ has order $p-1$, so the two restrictions agree.
\end{proof}
\subsection{Separation from arbitrary character orders}
The preceding cyclotomic result compares two characters whose orders
are both divisors of $D_n(p)$. A cancellation twist, however, may
place only the specified target in this subgroup. The next Fourier
calculation permits comparison with a character of arbitrary order.

For $M=p^m-1$, use the normalized Fourier coefficient
\[
 \widehat F_\chi(\lambda)=\frac{1}{\varphi(M)}
 \sum_{u\in U_M}F_\chi(u)\lambda(u).
\]
The profile of the trivial character is identically zero.

For a fixed Fourier character, a surviving coefficient has phase depending on the normalized unit exponent and absolute value depending only on the order. We will use its magnitude to constrain unknown orders and its phase to distinguish characters within an order.

\begin{lemma}\label{lem:primitive-comparison}
Let $\chi=\omega^{-Ma/r}$ have exact order $r>1$, with $a\in U_r$.
Let $\lambda$ be a primitive nonprincipal Dirichlet character of
conductor $f\mid M$ with $\lambda(p)=1$, also viewed as a character
of $U_M$ by inflation. Then $\widehat F_\chi(\lambda)=0$ if $f\nmid r$.
If $f\mid r$, this coefficient is
\begin{equation}\label{eq:normalized-coeff}
 -\frac{m(p-1)}{\varphi(r)}\lambda(a)^{-1}L(0,\lambda)
 \prod_{\substack{\ell\mid r\\\ell\nmid f}}(1-\lambda(\ell)).
\end{equation}
In particular, if $\lambda$ is odd of conductor exactly $r$ and
$\lambda(p)=1$, any character with the same ideal must be nontrivial,
of order $s$ divisible by $r$, and
\begin{equation}\label{eq:totient-budget}
 \frac{\varphi(s)}{\varphi(r)}=
 \prod_{\substack{\ell\mid s\\\ell\nmid r}}|1-\lambda(\ell)|.
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Determine which coefficients can be nonzero}
The profile on $U_M$ is pulled back from the function
$u\mapsto w_{m,p,r}(au)$ on $U_r$. Let $K_r=\ker(U_M\to U_r)$. On a fibre $u_0K_r$, the profile is
constant and the sum of the Fourier character is
\[
 \sum_{v\in K_r}\lambda(u_0v)=\lambda(u_0)\sum_{v\in K_r}\lambda(v).
\]
The last sum is zero if the restriction of $\lambda$ to $K_r$ is
nontrivial: multiplying the summation variable by an element on
which $\lambda$ is not one leaves the sum unchanged while
multiplying it by a nonidentity root of unity. Otherwise the sum
is $|K_r|$. Thus a coefficient can be nonzero only if $\lambda$
factors through $U_r$, which is equivalent to $f\mid r$ by the
conductor property.

\proofstep{Compute the surviving coefficient}
When $f\mid r$, the average over $U_M$ equals the average over $U_r$.
Changing variables $v=au$ gives
\[
 \widehat F_\chi(\lambda)=\frac{\lambda(a)^{-1}}{\varphi(r)}
 \sum_{v\in U_r}w_{m,p,r}(v)\lambda(v).
\]
Proposition~\ref{prop:p-ary} and the conductor-lifting formula give
\eqref{eq:normalized-coeff}. Here the omitted Euler factors account
for primes dividing $r$ but not $f$.

\proofstep{Use a primitive odd character to compare orders}
If $f=r$ and $\lambda$ is odd, the product of Euler factors is empty
and $L(0,\lambda)\ne0$. Thus this coefficient is nonzero. A character
of order $s$ with the same ideal has the same profile, so its
coefficient must also be nonzero. The first step gives $r\mid s$.
Comparing the absolute values of the two coefficients using
\eqref{eq:normalized-coeff} and cancelling the common nonzero factor
$m(p-1)|L(0,\lambda)|$ gives \eqref{eq:totient-budget}.
\end{proof}

The totient ratio in \eqref{eq:totient-budget} can be compensated only by newly introduced Euler factors of magnitude at most two. For example, at $p=3,m=5$, the quadratic character modulo $11$ has $L(0,\lambda)=1$. At orders $11$ and $121$ its unnormalized coefficient (unit exponent one) is $-10$ in both cases, whereas the normalized coefficients are $-1$ and $-1/11$, respectively. Their magnitudes cannot agree.

\begin{lemma}[Order separation after cancellation]\label{lem:cancel-order}
Let $m$ be odd and $r>1$ divide $p^m-1$. Assume that for every
$\ell^e\parallel r$ one has $\ord_\ell(p)=\ord_{\ell^e}(p)=h$,
where $h\ge3$ is odd. If a character $\chi$ of order $r$ and a
character $\chi'$ of order $s$ on $\F_{p^m}^\times$ have equal
Gauss-sum ideals, then either $s=r$ and $\chi'$ is a Frobenius
conjugate of $\chi$, or $s=3r$ with $3\nmid r$, $3\mid m$ and
$p\equiv1\pmod3$. In particular, if $m$ is a prime at least five,
only Frobenius conjugacy is possible.
\end{lemma}
\begin{proof}
\proofstep{Reduce to odd orders with trivial restriction}
The hypothesis implies $\gcd(r,p-1)=1$, so $\chi$ is trivial on
$\F_p^\times$. By Lemma~\ref{lem:central}, the same is true of $\chi'$.
Thus $s\mid(p^m-1)/(p-1)$, which is odd since $m$ is odd (also when
$p=2$). The trivial character is excluded by its unit ideal.

\proofstep{Compare a single nonzero Fourier coefficient}
Lemmas~\ref{lem:primitive-witness} and \ref{lem:primitive-comparison}
give $r\mid s$ and the identity \eqref{eq:totient-budget}. Expand the
left-hand side into contributions from old and new primes:
\[
 \frac{\varphi(s)}{\varphi(r)}=
 \prod_{\ell\mid r}\ell^{v_\ell(s)-v_\ell(r)}
 \prod_{\substack{\ell\mid s\\\ell\nmid r}}
       \ell^{v_\ell(s)-1}(\ell-1).
\]
Every old-prime factor is at least one. Every new-prime factor is
at least two, because $s$ is odd. But the right-hand side of
\eqref{eq:totient-budget} contributes at most two per new prime.
Equality is possible only if no old exponent increases and each new
prime contributes exactly two. The only possibility for a new prime
is $\ell=3$ with exponent one.

Consequently $s=r$ or $s=3r$ with $3\nmid r$. Within order $r$,
Theorem~\ref{thm:uniform-pary} and Lemma~\ref{lem:stick} imply
Frobenius conjugacy.

\proofstep{Determine when the extra prime $3$ can occur}
If $s=3r$, the odd cyclotomic quotient $(p^m-1)/(p-1)$ is divisible
by $3$. Modulo $3$ this quotient is $1$ if $p\equiv0,-1\pmod3$,
and is $m$ if $p\equiv1\pmod3$. Hence $p\equiv1\pmod3$ and $3\mid m$.
In particular, the second case cannot occur when $m$ is prime and
$m\ge5$.
\end{proof}

For the main converse in prime degree at least five, this order
bound suffices. The exact description of the $3r$ collision and the
classification of all trivial-restriction ideal fibres are needed
only for the reconstruction results and are treated in
Appendix~\ref{app:fibres}.

\readinghead{The possible extra factor $3$ really occurs}
Let $p=37$, $n=3$, $M=50652$, and compare the order-$7$ character
$\omega^{-M/7}$ with the order-$21$ character $\omega^{-M/21}$.
The residue sum identity gives the following complete description
of their profiles on the ambient unit group:
\[
\begin{array}{c|cc}
 u\bmod7 & 1,2,4 & 3,5,6\\\hline
 s_{37}((M/7)[u]_7) &36&72\\
 s_{37}((M/21)[u]_{21}) &36&72
\end{array}
\]
For the second row, the six units modulo $21$ in the first column
are $1,2,4,8,11,16$; the other six are $5,10,13,17,19,20$.
For example, the orbit of $1$ modulo $21$ under $37$ is
$1,16,4$, whose sum is $21$, giving weight $36$.

This agrees with the Fourier explanation: the odd mode
$\kappa_7$ survives induction from modulus $7$ to modulus $21$
with an Euler factor $2$, precisely compensating for the doubling
of the totient. The mode induced from modulus $3$ vanishes, and the
product $\kappa_3\kappa_7$ is even. The profiles therefore agree,
although the orders are different. The full labelled converse is
not contradicted: the two characters cannot have equal ideals at
all twists. The exact classification appears in
Lemma~\ref{thm:global-primitive}.

\subsection{Cancellation of the prime-field component}\label{subsec:cancellation}
For odd prime $n$, write $C=C_n(p)$ and $D=D_n(p)$, let $X$ be the
character group of $K^\times$, and denote its subgroup of order $t$
by $X_t$ for $t\mid p^n-1$. The group of norm lifts is
\[
 B=X_{p-1}.
\]
A common norm twist is multiplication by the same element of $B$.
Since $B$ is fixed pointwise by Frobenius, such multiplication does
not change whether two characters are Frobenius-conjugate.

The restriction map to $\F_p^\times$ has kernel $X_C$; on $B$ it is
the $n$th-power map on base-field characters. In particular, equal
ideals after a common twist force equal original restrictions by
Lemma~\ref{lem:central}. We use the following reductions.

\readinghead{What a norm twist can cancel}
It is helpful to view the character group as a product of cyclic
components of coprime orders. A norm lift can change only components
inside $B$. The restriction to $\F_p^\times$ determines some of
these components but may leave a kernel of order $n$ when $n\mid p-1$.
We must distinguish cancellation of the restriction from cancellation
of the entire component in $B$: the former uses information supplied
by the ideal, whereas the latter may require knowing the target.

\proofstep{Case 1: $n\nmid p-1$} If $n\nmid p-1$, then $D=C$ and $X=X_D\times B$. The restriction
determines the $B$-component. Explicitly, if $\chi_i=\theta\xi_i$ with
$\theta\in B$ and $\xi_i\in X_D$, the label $\theta^{-1}$ replaces both
characters by $\xi_i$. Their ideals at that label determine their
Frobenius orbits by Theorem~\ref{thm:primitive-part}.

\proofstep{Case 2: maximal $n$-primary order} Assume $n\mid p-1$ and write $p-1=n^a m_0$ with $a=v_n(p-1)$ and $(m_0,n)=1$.
We have the direct product decomposition
\[
 X=X_{n^{a+1}}\times X_{m_0}\times X_D.
\]
Restriction is injective
on $X_{m_0}$ and has kernel of order $n$ on $X_{n^{a+1}}$. Thus the
restriction determines the $X_{m_0}$-component and detects whether the
$n$-primary order is maximal, namely $n^{a+1}$ (equivalently, the
restriction has $n$-primary order $n^a$). In this maximal case cancel
only the $X_{m_0}$-component.

The resulting exact orders have the form
\[
 r=n^{a+1}d,\qquad d\mid D.
\]
Here $\ord_{n^{a+1}}(p)=n$ by lifting the exponent at $n$:
$p\equiv1\pmod{n^a}$ but $p\not\equiv1\pmod{n^{a+1}}$.
The other local orders are $n$ by the definition of $D$.
Theorem~\ref{thm:uniform-pary} requires equality of the orders at the
full prime powers, not at the underlying primes, so it applies even
though $\ord_n(p)=1$. It gives rigidity within each order.
In Lemma~\ref{lem:orders} the additional condition at a prime with
differing exponents is needed only for primes in $D$, since the
$n$-primary exponent is fixed; it is therefore satisfied. That lemma
separates the distinct orders.
In Cases 1 and 2 one label chosen from the restriction suffices.

\proofstep{Case 3: nonmaximal $n$-primary order} If the $n$-primary
order is at most $n^a$, the characters lie in $X_D\times B$.
A common norm lift cancels the restriction (choose a fixed inverse
$n$th root on the base character group), placing all candidates in
$C_0=X_{nD}$. There are now two cancellation choices, depending on the question.
If only the restriction is known, the common twist just described
places all candidates in $C_0$; this is the starting point for
adaptive reconstruction in Section~\ref{sec:adaptive}.

For a specified target we can instead cancel its entire
$B$-component, leaving a target of order $d\mid D$. Any competitor
with the same translated ideal also belongs to $C_0$. The unit ideal
isolates the trivial character; Lemma~\ref{lem:cancel-order}
isolates the nontrivial targets when $n\ge5$. For $n=3$, an
exception may occur; we handle it separately in the reconstruction
section.
For $n\ge5$ this proves the full ideal converse and single-target
separation.

For $p=11,n=5$, the decomposition is $X=X_{25}\times X_2\times X_{3221}$ and $B=X_5\times X_2$. The maximal case retains the $25$-component; in the nonmaximal case, cancellation of the restriction leaves $C_0=X_5\times X_{3221}$.

\readinghead{The Frobenius action must be simultaneous} Continue with $p=11,n=5$ and $r=25\cdot3221=80525$. The unit $g=32211$ modulo $r$ is $11$ modulo $25$ and $1$ modulo $3221$. The characters $\omega^{-2}$ and $\omega^{-64422}$ have exact order $r$ and are related by $g$. They are locally Frobenius-conjugate, but a common Frobenius exponent would need to be both $1$ and $0$ modulo $5$. Their restrictions agree, yet their digit sums are $2$ and $22$, respectively. The rigidity theorem on the whole modulus excludes such unsynchronized multipliers.

In Cases 1 and 2 the restriction determines a separating label. In Case 3, for $n\ge5$, a separating label exists for each specified target, but may depend on its unknown component. The complete-spectrum converse allows that choice; the adaptive problem requires a choice using only observed data.

\subsection{Completion of the converse}

\needspace{4\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:intro-p}]
It suffices to show that equality of labelled ideal spectra forces
Frobenius conjugacy. For $n\ge5$ this follows from the cancellation argument in
Section~\ref{subsec:cancellation}, which supplies a separating label
for $\chi_1$ without any auxiliary twists.
For $n=2,3$, set $M=p^n-1$ and $C=M/(p-1)$, and write $\chi_1=\omega^{-a}$ and
$\chi_2=\omega^{-b}$ in the Teichm\"uller normalization of
\eqref{eq:stickelberger}. The norm lifts have exponents $tC$ for
$0\le t<p-1$. Equality at one chosen prime above $p$ therefore
implies the hypothesis of Lemma~\ref{lem:low-degree}, which gives
$b\equiv p^ja\pmod M$. The other two implications follow from
Frobenius invariance and equality of principal ideals for equal values.
\end{proof}

\begin{remark}
For primes $p,n$ the converse can be stated entirely in integers.
With $M=p^n-1$ and $C=M/(p-1)$, for $0\le a,b<M$ the equalities
\[
 s_p([u(a+tC)]_M)=s_p([u(b+tC)]_M)
 \quad(u\in U_M,\ 0\le t<p-1)
\]
are equivalent to $b\equiv p^ja\pmod M$ for some $0\le j<n$, by
\eqref{eq:common-profile} and Theorem~\ref{thm:intro-p}.
For $n=2,3$ Lemma~\ref{lem:low-degree} shows that $u=1$ alone suffices.
\end{remark}

\section{Reconstruction from few twists}\label{sec:adaptive}
We now study the number of labels needed for reconstruction in odd prime degree. The distinction between a target-specific label, an adaptive choice for an unknown target, and labels fixed before observing any ideal is essential.

The cancellation of Section~\ref{subsec:cancellation} reduces the
remaining cases to $n\mid p-1$ and to $C_0=X_{nD}$, the kernel of
prime-field restriction, with $D=D_n(p)$. As before $X_t$ is the
subgroup of order $t$ of the character group of $K^\times$. For a
norm lift $\nu=\eta\circ N$, the observation at $\nu$ means
$I(\chi\nu)$; surjectivity of $N$ makes the label $\eta$ unique.

For a first ideal $J$, the candidates are the Frobenius orbits in the fibre $I^{-1}(J)$. By Lemma~\ref{lem:central}, they have a common restriction. A second label must distinguish all orbits in this fibre, not merely isolate one candidate, and need not distinguish all orbits outside it. This is the advantage of adaptivity.

\subsection{The exceptional ideal fibres}
An ideal fibre is the set of Frobenius orbits having the same ideal.
The following classification identifies exactly when a single
untwisted ideal can fail to distinguish orbits after cancellation.
The proof is deferred to Appendix~\ref{app:fibres}; the exact matching
rule in the cross-order exception is given there as well.

\needspace{17\baselineskip}
\begin{proposition}\label{thm:central-fibres}
Let $n$ be an odd prime. In $\F_{p^n}^\times$, consider characters
trivial on $\F_p^\times$, i.e., of order dividing $C_n(p)$.
If $n\nmid p-1$, their individual Gauss-sum ideals determine them up to
Frobenius, even against arbitrary characters. Suppose $n\mid p-1$
and put $D=D_n(p)$.

For orders $r\mid D$ or $r=n$, the within-order ideal fibres are
single Frobenius orbits. For $r=nd$ with $1<d\mid D$, the following
table gives the size of each ideal fibre restricted to characters of
exact order $r$, measured in Frobenius orbits.
\[
\begin{array}{c|l|c}
 n & \text{Condition on }d & \text{Size}\\ \hline
 n\ge5 & d\ne2n+1\text{ or }d\text{ is composite} &1\\
 n=5 & d=11 &4\\
 n\ge7 & d=2n+1\text{ is prime} &2\\ \hline
 n=3 & d=7 &2\\
 n=3 & d=13 &4\\
 n=3 & d\notin\{7,13\} &1
\end{array}
\]
Different orders give disjoint ideal fibres, with the sole exception
of $n=3$ and $\{r,s\}=\{7,21\}$ when $7\mid D$. In this case there
are two common ideals, each with one order-$7$ orbit and two order-$21$
orbits, with matching criterion as in Lemma~\ref{thm:global-primitive}.
The trivial character is always isolated.
\end{proposition}

\noindent\emph{Comparison with the quadratic-field classification.}
The nontrivial within-order exceptions $r=21,39,55$ in
Proposition~\ref{thm:central-fibres} are related to the previously
classified cases of Gauss sums with a power in a quadratic field.
In fact, Momihara \cite[Corollary~4.6 and Table~1]{Momihara} lists
the corresponding subgroups generated by $p$ in $U_r$ for degrees
$3,3,5$, respectively (representatives $4,16,16$ for $p$).
By the formula for $\mu(G)$ in Section~\ref{subsec:powers} and the orbit-stabilizer formula,
$\mu(G)=2$ yields fibre size $\varphi(r)/(2n)$ for each of these
orders, namely $2,4,4$. Thus those within-order exceptional sizes
also follow from the earlier quadratic-field classification.
The proposition gives a uniform description for all odd prime degrees,
including the higher-degree case $r=n(2n+1)$ with $n\ge7$, and
separates different orders, with the explicit matching rule for the
order-$7$/order-$21$ exception. The proof is included to establish
these properties together for the subsequent reconstruction arguments.

For $n\ge5$, this proposition says that every ambiguity after
cancellation occurs among characters of order $n(2n+1)$, and only
when $2n+1$ is a prime divisor of $D$. For $n=3$, the only
exceptional orders are $7,21,39$ (with the cross-order collision
between $7$ and $21$). We use these exceptional orders to construct a
suitable auxiliary twist.

For instance, at $p=31,n=5,r=55$, there are $\varphi(55)/5=8$ orbits. The only active mode is $\kappa_5\kappa_{11}$, of order two; the index formula in Appendix~\ref{app:fibres} gives two ideals, each shared by four orbits.

\subsection{Uniform auxiliary twists}\label{subsec:uniform-auxiliary}
\begin{lemma}\label{lem:adaptive-auxiliary}
Suppose $n$ is an odd prime dividing $p-1$, let $a=v_n(p-1)$,
and write $D=D_n(p)$. Denote by $C_0$ the subgroup of characters of
order dividing $nD$ (the kernel of prime-field restriction).
In each of the following cases there is a fixed norm lift $\vartheta$
for which $\xi\mapsto I(\xi\vartheta)$, $\xi\in C_0$, is injective
modulo Frobenius:
\begin{enumerate}
\item $a\ge2$; take $\vartheta$ of order $n^a$;
\item $n\ge5$ and $p-1$ has a divisor $k$ coprime to $n$ that is
$8$, $9$, or a prime at least five; take $\vartheta$ of order $k$;
\item $n=3$ and $p-1$ has a divisor $k$ that is $16$ or a prime
at least five; take $\vartheta$ of order $k$.
\end{enumerate}
\end{lemma}

The proof of Lemma~\ref{lem:adaptive-auxiliary} is given in
Appendix~\ref{app:twists}.

For $n=3$ and $3\mid p-1$, a fixed auxiliary twist always exists on
$C_0$. If neither (1) nor (3) of Lemma~\ref{lem:adaptive-auxiliary}
applies, then $p-1=3\cdot2^b$, $1\le b\le3$, leaving $p=7,13$.
Here $D=19,61$, respectively, and $3\notin\langle p\bmod D\rangle$.
Proposition~\ref{thm:central-fibres} then gives injectivity on $C_0$
with the identity twist.

A known auxiliary component of coprime order can adjust the parity of a Fourier mode without contributing to the unknown multiplier: the multiplier is the identity on the fixed component. Primitive active modes also detect the new exact order. This is why the auxiliary factors in Lemma~\ref{lem:adaptive-auxiliary} address both order separation and same-order rigidity.

Concretely, if $\chi=\omega^{-A}$, a twist with exponent $tC$ cancels its restriction precisely when $nt\equiv-A\pmod{p-1}$. The congruence has one solution when $n\nmid p-1$, and when $n\mid p-1$ it has $n$ solutions if $n\mid A$ (the nonmaximal case) and none otherwise. The residue of $A$ modulo $p-1$ is determined by the first ideal.

\subsection{Pointwise separation and the exceptional order}
\begin{proof}[Proof of Theorem~\ref{thm:pointwise}]
Fix the target $\chi$. Section~\ref{subsec:cancellation} supplies a
separating label except possibly in the nonmaximal case with $n=3$.
In that case cancel the restriction of $\chi$ and compose this norm
lift with the fixed cubic-degree auxiliary twist just constructed.
Any competitor having the same ideal at this label must have the
same restriction as $\chi$ by Lemma~\ref{lem:central}, after removing
the common twist from both restrictions. After cancellation it thus
belongs to $C_0$. The auxiliary twist is injective on its Frobenius
orbits, proving conjugacy. Removing any common norm lift preserves
conjugacy since it is Frobenius-fixed. The reverse implication follows
from Frobenius invariance of Gauss sums.
\end{proof}

\begin{lemma}\label{lem:adaptive-cubic}
Suppose $n\ge5$ is prime, $n\mid p-1$, and $\ell=2n+1$ is prime
with $\ell\mid D_n(p)$. If $3\mid p-1$, fix a norm lift $\vartheta$ of
order $3$. The map $\xi\mapsto I(\xi\vartheta)$ separates all
Frobenius orbits of characters of exact order $n\ell$. Moreover, no
such ideal equals $I(\vartheta)$.
\end{lemma}
\begin{proof}
\proofstep{Find two active characters}
Here $n\equiv5\pmod6$ (otherwise $\ell$ is divisible by $3$), so
$\ell\equiv11\pmod{12}$ and $\kappa_\ell(3)=1$. Choose a faithful
character $\alpha$ of $U_n$, which is odd. The two modes
\[
 \kappa_3\alpha\kappa_\ell,\qquad \alpha^2\kappa_\ell
\]
are odd and trivial on $p$. The first has conductor $3n\ell$,
and the second survives the omitted Euler factor at $3$, because
$\alpha^2(3)\ne1$ by faithfulness and $n\ge5$. Both are active
on $U_{3n\ell}$.

It is useful to identify the two unknowns before solving the
constraints. The unknown class modulo $n$ is measured by the
faithful character $\alpha$, and the unknown class modulo $\ell$
up to Frobenius is measured by $\kappa_\ell$. The latter is only a
sign, since $U_\ell/\langle p\rangle$ has order two. Without the
cubic twist, the even mode $\alpha\kappa_\ell$ cannot be used.
Multiplying it by the odd $\kappa_3$ makes it an active odd mode.
The second mode has a different power of $\alpha$, so the two
constraints together can separate these two unknowns. A single
constraint coupling them would not in general suffice.

\proofstep{Use the two constraints to separate the orbit}
A multiplier $g$ between two twisted characters
has $3$-component one since the cubic lift is fixed. Equality of
ideals thus gives
\[
 \alpha(g_n)\kappa_\ell(g_\ell)=1,
 \qquad \alpha(g_n)^2\kappa_\ell(g_\ell)=1.
\]
Dividing yields $g_n=1$ by faithfulness and then
$\kappa_\ell(g_\ell)=1$. As $\ker\kappa_\ell=\langle p\rangle$
on $U_\ell$, the characters are conjugate.

\proofstep{Exclude the order-three ideal}
The first mode has
conductor $3n\ell$, excluding equality with an order-$3$ ideal by
Lemma~\ref{lem:primitive-comparison}.
\end{proof}

\subsection{Two adaptive observations}\label{subsec:adaptive-protocol}
First observe $I(\chi)$ and recover $\rho=\chi|_{\F_p^\times}$ by
Lemma~\ref{lem:central}. In the coprime and maximal regimes, $\rho$
already determines a separating cancellation. In most other cases
it determines a cancellation followed by a fixed auxiliary twist.
The only remaining regime is the following one.

\begin{lemma}[Residual reconstruction]\label{lem:residual}
Suppose $n\ge5$ is prime and $p-1=2^b3^c n$, where
$b\in\{1,2\}$ and $c\in\{0,1\}$. In the nonmaximal regime of
Section~\ref{subsec:cancellation}, a second norm-twist label can
be selected as a function of $I(\chi)$ so that the first and second
ideals together determine the Frobenius orbit of $\chi$.
\end{lemma}
The proof in Appendix~\ref{app:twists} gives an explicit selection
rule. The only obstruction left after cancellation has order
$n\ell$, where $\ell=2n+1$ is a prime dividing $D$. In this event
$3\mid p-1$, and a cubic auxiliary norm lift is available. The first
ideal tells us whether ordinary cancellation is enough or whether
this auxiliary lift is needed.

\begin{proof}[Proof of Theorem~\ref{thm:adaptive}]
\proofstep{Recover the restriction and choose an ordinary twist} Recover the restriction from the first ideal by Lemma~\ref{lem:central}.
In the first two cases of Section~\ref{subsec:cancellation} (the coprime
and maximal regimes), a separating cancellation is determined by this
restriction. For $p=2$ the first ideal alone suffices. In the nonmaximal
case choose the fixed cancellation of the restriction there, leaving
an unknown character in $C_0$. If Lemma~\ref{lem:adaptive-auxiliary}
applies, compose the cancellation with its fixed auxiliary lift;
this single second observation separates every candidate. For $n=3$
we have already constructed such an auxiliary lift in every case.
All these choices depend only on $p,n$ and the restriction recovered
from the first ideal, not on the unknown orbit.

\proofstep{Handle the residual regime}
If neither (1) nor (2) of Lemma~\ref{lem:adaptive-auxiliary} applies
and $n\ge5$, then necessarily
$p-1=2^b3^c n$ with $b\in\{1,2\}$ and $c\in\{0,1\}$:
otherwise $p-1$ would contain $n^2$, $8$, $9$, or a prime at least
five distinct from $n$. Lemma~\ref{lem:residual} handles this last
regime. In every case the second label is a function of the first
ideal alone, with $p,n$ fixed.

\proofstep{Sharpness of the observation bound}
Finally, Example~\ref{ex:no-fixed-twist} shows that for $(p,n)=(3,11)$
no fixed label distinguishes all Frobenius orbits. Since the first
label must be chosen before any observation, the uniform bound of
two is sharp. Example~\ref{ex:two-observation-degree-two} shows that
two observations need not suffice in degree two.
\end{proof}

\readinghead{A complete numerical reconstruction in the residual case}
Take $p=31$, $n=5$, and set $M=31^5-1$, $d=M/55$. Let
$\theta=\omega^{-M/2}$ and $\vartheta=\omega^{-M/3}$ be the
quadratic and cubic norm lifts. Suppose that the first observed
profile is constant with value $75$ and has the restriction of
$\theta$. This is the residual case $k=2$ in the proof of
Lemma~\ref{lem:residual}. The possible candidates are the orbit of
$\theta$ itself and the eight orbits of $\theta\xi$ with $\xi$ of
exact order $55$; the proof in Appendix~\ref{app:twists} excludes
other orders. Representatives for these nine orbits are
\[
 \chi_a=\theta\omega^{-ad},\qquad
 a\in\{0,1,2,3,4,6,8,12,19\}.
\]
Every one has constant first profile $75$. The selection rule
chooses $\nu=\theta^{-1}\vartheta$. The resulting exponent for
candidate $a$ is $M/3+ad$, so the second ideal can be computed by
\eqref{eq:common-profile}. In fact, just the three unit multipliers
$1,7,37$ suffice to distinguish these nine candidates:
\[
\begin{array}{r|c|rrr}
 &\text{First profile}&\multicolumn{3}{c}{\text{Second profile (selected entries)}}\\
 a&\text{constant}&u=1&u=7&u=37\\\hline
 0&75&50&50&50\\
 1&75&110&80&50\\
 2&75&80&80&80\\
 3&75&50&50&110\\
 4&75&80&80&50\\
 6&75&50&50&80\\
 8&75&80&110&50\\
 12&75&50&80&80\\
 19&75&80&50&80
\end{array}
\]
All entries in the last three columns are
$s_{31}([u(M/3+ad)]_M)$. To reproduce an entry, first reduce the
exponent modulo $M$, then divide successively by $31$ and sum the
remainders. Thus the calculation uses integer arithmetic only. For instance, if the second observed ideal
has these entries $(80,110,50)$, its unique candidate is the orbit
of $\chi_8$. The three displayed entries come from a single ideal
observation; they are not three additional twist labels.

The choice of the second label depends only on the first ideal, not on the unknown exponent. The lower-bound examples below distinguish the failure of a fixed label, the failure of an adaptive second label on a whole first fibre, and the failure of a pair fixed independently of the restriction.

\subsection{Lower bounds and fixed labels}\label{subsec:fixed-labels}

\begin{example}\label{ex:degree-two-obstruction}
Take $(p,n)=(3,2)$. For the character $\omega^{-2}$, the only
available norm-twist shifts of the exponent are $0$ and $4$ modulo $8$.
The three exponents $2,4,6$ have ternary digit sum $2$ at every unit
multiplier. At shift $0$ the character has the same ideal as that of exponent
$4$; at shift $4$ it has the same twisted ideal as the character of
original exponent $0$ (whose shifted exponent is $4$). Neither is in
the orbit $\{2,6\}$. Thus no single twist separates this orbit.
\end{example}

\begin{example}\label{ex:no-fixed-twist}
A twist fixed independently of the target cannot always distinguish
all orbits by their ideals. We use the known pure Gauss-sum case
$(r,n,p)=(46,11,3)$, listed in \cite[Theorem~3.9]{MomiharaPure}
(see also the purity theory of \cite{Evans1981}). For completeness,
take $p=3$, $n=11$, $r=46$ and $d=(3^{11}-1)/46=3851$. The group $U_{46}$ has two cosets of
$\langle3\rangle$, represented by $1$ and $5$. Direct base-three
expansion gives
\[
 s_3(d)=s_3(5d)=11,
\]
as seen from the base-three words $00012021122$ and $00222102011$.
The weight function is constant on each of the two cosets, so
\eqref{eq:common-profile} gives $I(\omega^{-d})=I(\omega^{-5d})$,
although the characters are not Frobenius-conjugate.
Multiplication by any fixed norm lift is a bijection commuting with
Frobenius. Applying its inverse to this pair gives two distinct
orbits with equal ideals at the prescribed twist.
\end{example}

\begin{example}\label{ex:two-observation-degree-two}
Let $(p,n)=(5,2)$, so $M=24$ and $C=6$. The three exponents $4,8,12$
represent distinct $5$-Frobenius orbits. For the unit multipliers
$1,5,7,11,13,17,19,23$ put $A=(2,2,6,6,2,2,6,6)$, $B=(6,6,2,2,6,6,2,2)$,
and let $\mathbf4,\mathbf0$ denote the constant vectors. Their complete
ideal profiles after each available twist are
\[
\begin{array}{c|cccc}
 a & t=0 & t=1 & t=2 & t=3\\\hline
4&\mathbf4&A&\mathbf4&B\\
8&\mathbf4&B&\mathbf4&A\\
12&\mathbf4&B&\mathbf0&A
\end{array}
\]
by direct base-five digit sums of $[u(a+6t)]_{24}$. All three orbits
have the same first observation at $t=0$, and no second label
separates all three. For any other prescribed first label, translate
these three exponents by the negative of that norm-twist shift. The
same obstruction applies to any adaptive choice of the second label.
Thus at least three observations can be necessary in degree two,
although Theorem~\ref{thm:intro-p} still gives the complete-spectrum
converse.
\end{example}

\begin{example}\label{ex:fixed-lower}
The adaptive bound does not give a uniform bound of two fixed labels.
Take $(p,n)=(31,5)$, put $M=31^5-1$, and consider the subgroup of
character orders dividing $R=330$. Write its members as
$\omega^{-aM/R}$, with $a$ modulo $R$. A norm-twist label $t$ adds
$11t$ to $a$. Translate the first label to zero. The orbits of
multiplication by $U_{30}$ on the nonzero residues modulo $30$ are
classified by $\gcd(t,30)$, and every unit modulo $30$ lifts to a unit
modulo $330$. Thus, after unit multiplication, the second label may
be taken to be a proper positive divisor of $30$ (if the labels
coincide, any pair with equal first profiles suffices).
For $F(a)=(s_{31}((M/R)[ua]_R))_{u\in U_R}$, the following pairs
satisfy $F(a)=F(b)$ and $F(a+11t)=F(b+11t)$:
\[
\begin{array}{c|rrrrrrr}
 t&1&2&3&5&6&10&15\\ \hline
 a&9&27&9&10&3&1&3\\
 b&39&39&21&70&21&19&21
\end{array}
\]
These equalities follow by direct integer digit sums (or by
\eqref{eq:digit}). In each pair the two exponents are not conjugate
under multiplication by $31$, and both are nonzero modulo $11$;
thus both characters are regular. Equality of their first ideals
also gives equality of their prime-field restrictions by
Lemma~\ref{lem:central}. Translation and multiplication by units
preserve these properties. Thus for every pair of fixed labels there
are two nonconjugate regular characters with equal restrictions and
identical observations at both labels. The common restriction can
depend on the chosen pair of labels. In particular, this rules out a
uniform pair of labels even when the restriction is supplied alongside
the observations, but not a pair chosen as a function of a restriction
known in advance.
\end{example}

\begin{corollary}\label{cor:known-central}
Let $p$ be prime, $n$ an odd prime, and $\rho$ a character of
$\F_p^\times$. There are two labels $\eta_1,\eta_2\in
\widehat{\F_p^\times}$, depending only on $p,n,\rho$, such that
\[
 \chi\longmapsto \bigl(I(\chi(\eta_1\circ N)),
 I(\chi(\eta_2\circ N))\bigr)
\]
is injective on Frobenius orbits of characters satisfying
$\chi|_{\F_p^\times}=\rho$. Thus, on each prescribed restriction fibre,
at most two nonadaptive observations suffice.
\end{corollary}
\begin{proof}
In the coprime and maximal regimes of Section~\ref{subsec:cancellation},
one cancelling norm lift determined by $\rho$ suffices. In the
nonmaximal regime, fix a cancelling norm lift $\nu_0$ depending only on
$\rho$, so that $\xi=\chi\nu_0\in C_0$ for every character in the fibre.
If Lemma~\ref{lem:adaptive-auxiliary} applies, or if $n=3$ (including
the two small primes treated after that lemma), one may use the label
of $\nu_0\vartheta$ with the fixed auxiliary lift $\vartheta$.

It remains to consider the residual regime of Lemma~\ref{lem:residual}, with $n\ge5$ and $p-1=2^b3^c n$.
If $\ell=2n+1$ is not prime or does not divide $D$, Proposition~\ref{thm:central-fibres}
shows that $I(\xi)$ alone is injective modulo Frobenius. Otherwise,
as shown in the proof of Lemma~\ref{lem:residual}, $c=1$ and a cubic
norm lift $\vartheta$ is available. Choose the two labels of $\nu_0$ and $\nu_0\vartheta$
before any ideal is observed. Equality of the first ideals implies
Frobenius conjugacy unless both translated characters have exact
order $n\ell$, by Proposition~\ref{thm:central-fibres}. In that
exceptional order, equality of the second ideals forces conjugacy by
Lemma~\ref{lem:adaptive-cubic}. Removing the common norm lift
preserves conjugacy. This proves the assertion in all cases.
\end{proof}

\section{Counterexamples over a nonprime base field}\label{sec:nonprime}
The positive results concern prime base fields. Over $\F_4$ a
semiprimitive Gauss-sum evaluation produces large collections of
regular characters whose full labelled spectra agree, even when
the prime-degree extension and the restriction are prescribed.

\begin{proof}[Proof of Proposition~\ref{prop:nonprime-counterexamples}]
The construction uses the intermediate field $E=\F_{2^n}$ inside
$K=\F_{4^n}=\F_{2^{2n}}$. We will first find a large subgroup of
characters with a common Gauss sum, and then show that all norm
twists preserve the required part of this subgroup.

\proofstep{A common Gauss-sum value}
Let $A$ be the subgroup of characters of $K^\times$ trivial on
$E^\times$. Since $|K^\times/E^\times|=2^n+1$, we have $|A|=2^n+1$.
For $\theta\in A\setminus\{1\}$, group the Gauss sum by the cosets
$xE^\times$:
\[
 G(\theta)=\sum_{xE^\times\in K^\times/E^\times}
 \theta(x)\sum_{y\in E^\times}\psi_K(xy).
\]
Since $K/E$ is quadratic in characteristic two,
$\Tr_{K/E}(x)=x+x^{2^n}$; this vanishes precisely for $x\in E$.
For $y\in E$, transitivity and $E$-linearity of the relative trace
give
\[
 \psi_K(xy)=(-1)^{\Tr_{E/\F_2}(y\Tr_{K/E}(x))}.
\]
If $\Tr_{K/E}(x)=0$, this is identically one in $y$. Otherwise it
is a nontrivial additive character of $E$, since multiplication by
a nonzero element of $E$ is bijective and the trace defines a
nontrivial additive character. Its sum over $E$ is zero; excluding
$y=0$ leaves $-1$. Therefore the inner sum is
\[
 \sum_{y\in E^\times}\psi_K(xy)=
 \begin{cases}
 2^n-1,&x\in E^\times,\\
 -1,&x\notin E^\times.
 \end{cases}
\]
The character induced by $\theta$ on $K^\times/E^\times$ is
nontrivial. Its sum over the nonidentity cosets is therefore $-1$.
It follows that
\[
 G(\theta)=(2^n-1)-(-1)=2^n.
\]
This is the usual semiprimitive evaluation (see \cite{HasseDavenport}).

\proofstep{Every norm twist has this same value}
Let $B_4$ be the subgroup of norm lifts from $\F_4^\times$.
It has order three. Since $3\mid 2^n+1$ and the full character group
is cyclic, $B_4\subset A$. For every $\chi\in A\setminus B_4$ and
$\eta\in\widehat{\F_4^\times}$ we have
\[
 \chi(\eta\circ N_4)\in A\setminus B_4.
\]
Thus every norm twist of $\chi$ has Gauss sum $2^n$.
A character is fixed by $4$-Frobenius precisely when its order
is a divisor of three, i.e., when it lies in $B_4$. Since $n$ is
prime, every character in $A\setminus B_4$ is regular.

\proofstep{Count the orbits with a prescribed restriction}
The restriction $A\to\widehat{\F_4^\times}$ is surjective. Indeed,
on $B_4$ it is an isomorphism, since
\[
 (\eta\circ N_4)|_{\F_4^\times}=\eta^n,\qquad 3\nmid n.
\]
Every restriction fibre in $A$ has $(2^n+1)/3$ elements, exactly one
of which belongs to $B_4$. All remaining characters belong to
regular orbits of length $n$ that stay in the fibre. The number of
such orbits is
\[
 \frac{(2^n+1)/3-1}{n}=\frac{2^n-2}{3n}.
\]
Summing over the three possible restrictions gives $(2^n-2)/n$
orbits in $A\setminus B_4$ altogether.
\end{proof}

As $n$ increases through the primes, the number of such orbits grows
exponentially. Replacing the canonical additive character of $\F_4$
by another nontrivial one scales the Gauss sum at label $\eta$ by
$\rho(c)^{-1}\eta(c)^{-n}$ for some $c\in\F_4^\times$. Hence the
collisions within each prescribed restriction persist.
Thus the conjecture holds in the stronger ideal-theoretic form over prime
base fields, but fails over general finite base fields even with a
prescribed central character.

For $n=5$, the order-$11$ characters in the kernel of restriction within $A$ form the two $4$-Frobenius orbits represented by exponent sets $\{1,4,5,9,3\}$ and $\{2,8,10,7,6\}$ modulo $11$. Both have spectrum $(32,32,32)$. Multiplying both by each norm lift gives the analogous pair for the other restrictions.

\section{Applications}\label{sec:applications}

\subsection{Fields generated by Gauss sums}
The rigidity theorem also determines a field of values whenever its
stabilizer conclusion holds. The following general formulation also proves the field-of-values
assertion in Theorem~\ref{thm:primitive-part}.

\begin{corollary}\label{cor:general-value-field}
Let $\chi$ have order $r>1$ on $\F_{p^m}^\times$ and suppose
$T_{p,r}=H_{p,r}$. Put $h=\ord_r(p)$ and
$c=\ord(\chi|_{\F_p^\times})$. Then
\[
 \Q(G(\chi))=\Q(\zeta_r)^{H_{p,r}}\,
 \Q(\zeta_p)^{\ker(\chi|_{\F_p^\times})},\qquad
 [\Q(G(\chi)):\Q]=c\,\frac{\varphi(r)}h.
\]
The juxtaposition denotes the compositum, with the usual cyclotomic
identifications of the two Galois groups.
\end{corollary}
\begin{proof}
In $L_r$ an additive-root automorphism $\tau_a:\zeta_p\mapsto\zeta_p^a$
fixing $\zeta_r$ sends $G(\chi)$ to $\chi(a)^{-1}G(\chi)$, so fixes its
ideal. By Lemma~\ref{lem:stick}, a joint multiplicative and additive
root automorphism fixing the value must have multiplicative coordinate
in $H_{p,r}$. That coordinate fixes the value by Frobenius invariance.
The remaining additive coordinate fixes the value precisely when
$\chi(a)=1$. The Galois group is the direct product $U_r\times U_p$, since
$\gcd(r,p)=1$. The value stabilizer is therefore precisely
$H_{p,r}\times\ker(\chi|_{\F_p^\times})$. Its index is
\[
 \frac{\varphi(r)(p-1)}{|H_{p,r}|\,|\ker(\chi|_{\F_p^\times})|}
 =\frac{\varphi(r)(p-1)}{h\,(p-1)/c}
 =c\frac{\varphi(r)}h.
\]
In the compositum $L_r$, the fixed field of this product subgroup
is the compositum of the two corresponding fixed fields. This
gives the claimed field and degree.
\end{proof}

For example, for order $133$ over $\F_{11^3}$, the restriction is trivial and the stabilizer is $\langle11\rangle$. Hence $\Q(G(\chi))=\Q(\zeta_{133})^{\langle\sigma_{11}\rangle}$ has degree $36$.

\begin{corollary}\label{thm:allprime}
Let $n$ be any prime number. For nontrivial complex multiplicative characters $\chi_1,\chi_2$ of $\F_{2^n}^{\times}$,
\[
I(\chi_1)=I(\chi_2)
\quad\Longleftrightarrow\quad G(\chi_1)=G(\chi_2)
\quad\Longleftrightarrow\quad
\chi_2=\chi_1^{2^j}\quad\text{for some }0\leq j<n.
\]
Furthermore, if $\chi$ has exact order $r>1$, then
\[
\Q(G(\chi))=\Q(\zeta_r)^{\langle\sigma_2\rangle},
\qquad [\Q(G(\chi)):\Q]=\varphi(r)/n,
\]
where $\sigma_2(\zeta_r)=\zeta_r^2$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{thm:allprime}]
If $n=2$, the two nontrivial characters of $\F_4^\times$ lie in a single
Frobenius orbit. The common value is rational by Frobenius invariance
and the fixed-field formula holds since $\varphi(3)/2=1$.
For every odd prime $n$, one has $D_n(2)=2^n-1$, so
Theorem~\ref{thm:primitive-part} gives both assertions directly.
\end{proof}

\subsection{Relation to powers of Gauss sums}\label{subsec:powers}

Let $\chi$ be a character on $\F_{p^m}^\times$, with $L_r=\Q(\zeta_r,\zeta_p)$ if its order is $r>1$. For nontrivial characters on the same field, equality of Gauss-sum
ideals is equivalent to their ratio being a root of unity: equality
of ideals makes the ratio a unit, every conjugate has absolute value
one, and Kronecker's theorem applies. The converse is immediate.
For a character of exact order $r>1$, define
\[
 \mu(G)=\min_{k\ge1}[\Q(G(\chi)^k):\Q].
\]
Then
\[
 \mu(G)=[U_r:T_{p,r}].
\]
Indeed, in $\Gal(L_r/\Q)=U_r\times U_p$ the ideal stabilizer is
$T_{p,r}\times U_p$: the second factor multiplies $G(\chi)$ by roots
of unity, and the first is handled by Lemma~\ref{lem:stick}. Every
value stabilizer of a positive power is contained in this ideal
stabilizer, since equality of positive powers of ideals implies
equality of ideals. Conversely, for every element of the ideal
stabilizer the ratio of the conjugate Gauss sum to the original is
a root of unity. Taking a common multiple of their orders makes all
these automorphisms fix the same power. Thus the minimum is attained
with fixed field $\Q(\zeta_r)^{T_{p,r}}$. This explains the connection
with Momihara's minimal-degree invariant and his results for
$\mu(G)=1,2$ \cite[Section~3]{Momihara}.

\subsection{Finite-field local converses}
The centre of $\mathrm{GL}_n(\F_p)$ consists of scalar matrices, and
under Green's parametrization the central character of a cuspidal
representation is the restriction of its parameter to $\F_p^\times$.
The following statement recasts the converse in the language of
fractional ideals of rank-one gamma factors. In particular no equality
of central characters needs to be assumed for the full converse.
For comparison, Soudry and Zelingher \cite[Theorem~1.5]{SoudryZelingher}
proved a converse theorem for irreducible generic representations over
arbitrary finite fields with the same central character, using equality
of Shahidi gamma factors against cuspidal twists of ranks up to
$\lfloor n/2\rfloor$. The result below concerns a more restricted class
of representations and base fields, but uses only rank-one twists and
only their fractional ideals in Nien's normalization.
\begin{corollary}\label{cor:local-converse}
Let $p,n$ be primes and $\psi_0$ a nontrivial additive character of
$\F_p$. Let $\pi_1,\pi_2$ be irreducible cuspidal complex
representations of $\mathrm{GL}_n(\F_p)$. In the finite-field gamma-factor
normalization of \cite{Nien2017}, suppose the labelled fractional
ideals generated by the gamma factors agree in $\mathcal L_n$:
\[
 \gamma(\pi_1\times\eta,\psi_0)\mathcal O_{\mathcal L_n}
 =\gamma(\pi_2\times\eta,\psi_0)\mathcal O_{\mathcal L_n}
 \qquad(\eta\in\widehat{\F_p^\times}).
\]
Then $\pi_1\simeq\pi_2$. In particular equality of the labelled
families of gamma factors implies isomorphism.
If $n$ is odd, for every specified $\pi_1$ one can choose a single
base-field character $\eta_{\pi_1}$ so that equality of the fractional
ideals at that label already forces $\pi_2\simeq\pi_1$.
Moreover, in odd prime degree an unknown irreducible cuspidal
representation is determined by at most two such fractional-ideal
observations, with the second label chosen from the first observation.
For any prime degree, a single such observation at a known label
determines the central character. In odd prime degree, if that central
character is prescribed in advance, at most two labels fixed in advance
suffice to determine the representation.
\end{corollary}
\begin{proof}
Let $\chi_i$ be regular multiplicative characters parametrizing $\pi_i$
under Green's correspondence. In the convention of
\cite[Theorem~1.1]{Nien2017}, after inversion of the summation variable,
\[
 \gamma(\pi_i\times\eta,\psi_0)
 =(-p^{-1}\eta(-1))^{n-1}
 G_{\psi_0}\bigl(\chi_i^{-1}(\eta^{-1}\circ N)\bigr),
\]
where $G_{\psi_0}$ uses the additive character $\psi_0\circ\Tr_{K/\F_p}$.
The nonzero factor belongs to $\mathcal L_n$ and is independent of $i$,
so it cancels in the fractional-ideal equalities. Inversion permutes
the base-field characters, and the change from $\psi_0$ to the canonical
character preserves ideal equalities. Theorem~\ref{thm:intro-p} makes
$\chi_1^{-1}$ and $\chi_2^{-1}$ Frobenius-conjugate, and hence so are
$\chi_1$ and $\chi_2$.
Green's parametrization now gives the asserted isomorphism. For odd $n$,
apply Theorem~\ref{thm:pointwise} to $\chi_1^{-1}$ and take the inverse
of its separating base-field twist in the displayed gamma-factor
formula. The same cancellation proves the one-label assertion.
For the adaptive assertion, divide each observed fractional ideal by
the known normalization ideal, and apply Theorem~\ref{thm:adaptive}
to the character $\chi^{-1}$, with the base-field labels inverted.
For central-character recovery use Lemma~\ref{lem:central} after
removing the known normalization and the known norm twist, and invert
the restriction. Corollary~\ref{cor:known-central}, applied to the
inverse parameter and its prescribed restriction, gives the fixed-label
assertion.
\end{proof}

The boundary in Proposition~\ref{prop:nonprime-counterexamples} is
also a boundary for the finite-field local converse itself. For every
prime $n\ge5$ and every prescribed central character of
$\mathrm{GL}_n(\F_4)$, Green's parametrization and the same gamma-factor
formula (with $q=4$ in place of $p$) yield at least $(2^n-2)/(3n)$
pairwise nonisomorphic cuspidal representations with identical
$\mathrm{GL}_1$-twisted gamma factors at all labels. The inversion in
that formula does not change the conclusion, and the prescribed
restriction ensures that the collisions persist for any nontrivial
base-field additive character. This contrasts with the ideal-theoretic
converse over $\F_p$; it concerns rank-one twists in the finite-field
setting, not a general local converse theorem over nonarchimedean fields.

\subsection{Norm-fibre support and shift periods}\label{sec:normfibres}
We apply the converse to shifts of the norm-twist spectrum. Fourier
inversion then gives the subgroup generated by the support of the
corresponding exponential sums on norm fibres.

\begin{proposition}\label{prop:norm-fibre}
Let $K=\F_{p^n}$ and let $\chi$ be any multiplicative character of
$K^\times$.  For $t\in\F_p^\times$, put
\[
B_\chi(t)=\sum_{\substack{x\in K^\times\\N(x)=t}}
\chi(x)\psi(x),\qquad
\mathcal G_\chi(\eta)=G(\chi(\eta\circ N)),
\]
where $\psi$ is the canonical additive character.
For a character $\delta$ of $\F_p^\times$, the following are equivalent:
\begin{enumerate}
\item $\mathcal G_\chi(\eta\delta)=\mathcal G_\chi(\eta)$
for every $\eta\in\widehat{\F_p^\times}$;
\item $B_\chi(t)=0$ for every $t\in\F_p^\times$ with
$\delta(t)\ne1$.
\end{enumerate}
In particular, if $n$ is prime, $n\mid p-1$, and $\delta$ has exact
order $n$, the second condition states
$\supp(B_\chi)\subseteq(\F_p^\times)^n$, where
$\supp(B_\chi)=\{t\in\F_p^\times:B_\chi(t)\ne0\}$.
\end{proposition}
\begin{proof}
Grouping the Gauss sum by norm values gives
\[
\mathcal G_\chi(\eta)=\sum_{t\in\F_p^\times}
B_\chi(t)\eta(t).
\]
Fourier inversion on $\F_p^\times$ says that
$\mathcal G_\chi(\eta\delta)=\mathcal G_\chi(\eta)$ for all $\eta$
if and only if $B_\chi(t)\delta(t)=B_\chi(t)$ for every $t$.
The kernel of a character of exact order $n$ on the cyclic group
$\F_p^\times$ is its subgroup of $n$th powers.
\end{proof}

A shift of the spectrum corresponds to multiplication by a norm lift, so the converse identifies periods with Frobenius conjugacies. Fourier inversion then determines the subgroup generated by the support, not necessarily the support itself.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:period-group}
Let $p,n$ be primes, let $\chi$ be a character of $\F_{p^n}^\times$
of exact order $r$, and put
\[
 P_\chi=\{\delta\in\widehat{\F_p^\times}:
 \mathcal G_\chi(\eta\delta)=\mathcal G_\chi(\eta)
 \text{ for all }\eta\in\widehat{\F_p^\times}\}.
\]
Define $P_\chi^{\mathrm{ideal}}$ by replacing each Gauss sum in this
condition by its principal ideal in $\mathcal L_n$. Then
$P_\chi^{\mathrm{ideal}}=P_\chi$, and this group is trivial except when
\begin{equation}\label{eq:period-exception}
 n\mid p-1,\qquad r\mid n(p-1),\qquad r\nmid p-1.
\end{equation}
In this exceptional case $P_\chi$ is the unique subgroup of order $n$
of $\widehat{\F_p^\times}$. Equivalently,
\[
 \big\langle\supp(B_\chi)\big\rangle=
 \begin{cases}
 (\F_p^\times)^n,&\text{if \eqref{eq:period-exception} holds},\\
 \F_p^\times,&\text{otherwise}.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Let $X$ be the character group of $K^\times$, $B$ its subgroup of norm
lifts, and $F$ the $p$-Frobenius on $X$. A shift by $\delta$ replaces
$\chi$ by $\chi(\delta\circ N)$, so Theorem~\ref{thm:intro-p} gives
$P_\chi^{\mathrm{ideal}}=P_\chi$. Via norm lifting the common period
group is the image of the homomorphism
\[
 \operatorname{Stab}_{\langle F\rangle}(\chi B)\longrightarrow B,
 \qquad F^j\longmapsto \chi^{p^j}\chi^{-1}.
\]
Indeed, the map takes values in $B$, and is a homomorphism because
$F$ fixes $B$ pointwise; the converse theorem identifies its image
with the periods. Its kernel is $\operatorname{Stab}_{\langle F\rangle}(\chi)$.
To compute the kernel and image sizes explicitly, the cyclic
subgroups $\langle\chi\rangle$ and $B$ intersect in a group of
order $\gcd(r,p-1)$. The image of $\langle\chi\rangle$ in $X/B$
therefore has order
\[
 r_0=\frac r{\gcd(r,p-1)}.
\]
The Frobenius orbit of $\chi$ has length $\ord_r(p)$, since
$\chi^{p^j}=\chi$ is equivalent to $r\mid p^j-1$. The same
argument in the quotient gives orbit length $\ord_{r_0}(p)$ for
$\chi B$. By orbit--stabilizer, their stabilizers in the cyclic
group of order $n$ have sizes $n/\ord_r(p)$ and $n/\ord_{r_0}(p)$.
Taking the ratio (domain size divided by kernel size) gives
\[
 |P_\chi|=\frac{n/\ord_{r_0}(p)}{n/\ord_r(p)}
 =\frac{\ord_r(p)}{\ord_{r_0}(p)},
\]
using $\ord_1(p)=1$. As $n$ is prime, the ratio is $n$ precisely
when $\chi$ is not fixed by $F$ but $\chi B$ is. Equivalently,
$r\nmid p-1$ but $r\mid(p-1)^2$. The identity
$\gcd(p^n-1,(p-1)^2)=(p-1)\gcd(n,p-1)$, obtained by reducing
$1+p+\cdots+p^{n-1}$ modulo $p-1$, gives \eqref{eq:period-exception}.
Otherwise the ratio is one. Finally Proposition~\ref{prop:norm-fibre}
identifies $P_\chi$ with the annihilator of $\langle\supp(B_\chi)\rangle$;
taking annihilators yields the asserted support formula.
\end{proof}

For example, write $\F_9=\F_3[i]$ with $i^2=-1$, take the generator $g=1+i$, and let $\chi(g)=\mathrm{i}$. With $\zeta=\exp(2\pi\mathrm{i}/3)$, summing the even and odd powers of $g$ (of norms $1$ and $-1$) gives $B_\chi(1)=\zeta^2-1+\zeta-1=-3$ and $B_\chi(-1)=0$. The nontrivial norm lift sends $\chi$ to $\chi^3$, explaining the nontrivial period.

\begin{corollary}\label{cor:norm-fibre-nonvanishing}
Let $p,n$ be primes with $n\mid p-1$, and let $r$ be the exact
order of $\chi$. Then $B_\chi(t)$ vanishes for
all $t\notin(\F_p^\times)^n$ if and only if
$r\mid n(p-1)$ and $r\nmid p-1$. In particular, for an odd prime $n$,
writing $a=v_n(p-1)$, if the $n$-primary order of $\chi$ is at most
$n^a$, then some $t\notin(\F_p^\times)^n$ has $B_\chi(t)\ne0$.
\end{corollary}
\begin{proof}
The subgroup $(\F_p^\times)^n$ is proper under the hypothesis, so the
first assertion is the support formula of Theorem~\ref{thm:period-group}.
In its exceptional case the $n$-primary order must be exactly $n^{a+1}$:
all prime-to-$n$ parts of $r$ divide $p-1$, and $r$ does not divide $p-1$.
This proves the second assertion.
\end{proof}

\appendix
\section{Classification of exceptional ideal fibres}\label{app:fibres}
This appendix completes the order-separation lemma by identifying the
only possible cross-order collision for a character satisfying the
strong local-order hypothesis. We then classify the fibres in the
kernel of prime-field restriction. These results are used in the
reconstruction argument, not in the proof of the main converse.

\begin{lemma}\label{thm:global-primitive}
Let $m$ be odd and $r>1$ divide $p^m-1$. Assume that for every
$\ell^e\parallel r$ one has $\ord_\ell(p)=\ord_{\ell^e}(p)=h$,
where $h\ge3$ is odd. In particular $h\mid m$ and $r$ is odd.
For a character $\chi$ of order $r$ and an
arbitrary character $\chi'$ of order $s$ on $\F_{p^m}^\times$,
$I(\chi)=I(\chi')$ implies $s=r$ or $s=3r$.
In the first case $\chi'$ is a $p$-Frobenius conjugate of $\chi$.
For a character $\chi'$ of order $3r$, equality of the ideals
holds precisely when
\begin{equation}\label{eq:cubic-exception}
 r=2h+1\text{ is prime},\qquad 3\mid h,\qquad p\equiv1\pmod3,
\end{equation}
and, writing $\chi=\omega^{-(p^m-1)a/r}$ and
$\chi'=\omega^{-(p^m-1)b/(3r)}$, one has
$\kappa_r(a)=\kappa_r(b)$ for the quadratic character $\kappa_r$ modulo $r$. In this exceptional regime, each
order-$r$ ideal fibre contains one order-$r$ orbit and two order-$3r$
orbits, and no others.
\end{lemma}
\begin{proof}

Lemma~\ref{lem:cancel-order} gives the two possible orders $r$ and
$3r$ and establishes Frobenius conjugacy in the first case.

\proofstep{Necessary conditions for a cross-order collision}
It also shows that the second case requires $3\nmid r$,
$p\equiv1\pmod3$ and $3\mid m$. To prove necessity in this case,
suppose $s=3r$ and $I(\chi)=I(\chi')$.

If there is a primitive even character of modulus $r$ trivial on $p$,
its product with the nonprincipal character modulo $3$ is primitive
odd of conductor $3r$ and trivial on $p$. This contradicts the
absence of such a Fourier mode at order $r$. By
Lemma~\ref{lem:primitive-witness}, $r=2h+1$ must be prime. Write
$\kappa_r$ and $\kappa_3$ for the quadratic characters of the two
prime moduli. Since $h$ is odd, $\kappa_r$ is odd, and the only
nonprincipal odd modes on $U_{3r}/\langle p\rangle$ are $\kappa_3$
and $\kappa_r$. The former is active exactly when
$\kappa_3(r)\ne1$, so it must be inactive. This says $r\equiv1\pmod3$,
or $3\mid h$. 
\proofstep{Sufficiency and matching of the two profiles}
Conversely, under \eqref{eq:cubic-exception}, $r\equiv7\pmod{12}$,
so quadratic reciprocity gives $\kappa_r(3)=-1$. The sole active mode
at $3r$ is then $\kappa_r$, with omitted Euler factor $2$, which
cancels the totient ratio $\varphi(3r)/\varphi(r)=2$ in
\eqref{eq:normalized-coeff}. The constant coefficients agree because
$w_{m,p,t}(u)+w_{m,p,t}(-u)=m(p-1)$ for $t=r,3r$. The two profiles agree exactly when the normalized unit exponents
$a$ and $b$ satisfy $\kappa_r(a)=\kappa_r(b)$. 
\proofstep{Count the Frobenius orbits}
In the exceptional
regime $3\mid h\mid m$ and $p\equiv1\pmod3$, so $3r\mid p^m-1$.
Each sign at order $r$ has $h$ unit exponents, and each sign at order
$3r$ has $2h$; in both cases the Frobenius orbit length is $h$.
This gives the stated fibre sizes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:central-fibres}]
The assertions for $r\mid D$ follow from Theorem~\ref{thm:primitive-part}
and Lemma~\ref{thm:global-primitive}; for $r=n$, a faithful odd character
modulo $n$ detects the full unit group. The case $n\nmid p-1$ follows
also from Lemma~\ref{lem:central}. 
\proofstep{Reduce the fibre count to a group index}
Assume $r=nd$, $d>1$. Write
$A=\widehat{U_n}$ and $X=\widehat{U_d/\langle p\rangle}$, with
$A^+,X^+$ their even subgroups. The dual of $U_r/\langle p\rangle$
is $A\times X$. Let $V$ be the subgroup generated by the nonprincipal
active Fourier modes (those with nonzero $L(0)$). The exact-order
characters form a torsor under $U_r$, and two of them have the same
ideal exactly when their multiplier lies in the annihilator of $V$.
More explicitly, fix $\chi_0$ of exact order $r$. The map
$u\mapsto\chi_0^u$ is a bijection from $U_r$ onto the characters
of exact order $r$, since $\chi_0^u=\chi_0^v$ if and only if
$u\equiv v\pmod r$. Frobenius orbits correspond to cosets modulo
$\langle p\rangle$. By the Fourier criterion two such cosets have
the same ideal precisely when their quotient lies in $V^\perp$.
Hence each fibre has size $|V^\perp|=[A\times X:V]$ in Frobenius
orbits. The number of distinct ideals among characters of this
order is correspondingly $|V|$.

For clarity, the parity in the product $A\times X$ is the product
of the two local parities, because $-1$ maps to $(-1,-1)$ under the
Chinese remainder theorem. Thus an odd mode must have precisely
one odd factor. The full-support condition excludes a principal
factor at $n$ and at every prime dividing $d$. Modes with a principal
factor are not automatically inactive: they must be checked through
omitted Euler factors. The distinction explains the separate
analysis of full-support modes and modes supported on only one
component.

\proofstep{Identify the full-support modes}
Let $F^+$ and $F^-$ consist of the even and odd elements of $X$,
respectively, that are nonprincipal at every local factor of $d$.
When $d$ has at least two prime factors, Lemma~\ref{lem:two-coordinate}
with either prescribed parity shows that both sets are nonempty and
that the quotients of pairs in either set generate $X^+$.
For prime-power $d$, the group $X$ is cyclic of even order
$b=\varphi(d)/n$, and $F^-=X\setminus X^+$, $F^+=X^+\setminus\{1\}$.
The pairwise quotients in $F^-$ generate $X^+$, and the same holds
for $F^+$ if $b\ge6$. The cases $b=2,4$
force $d$ prime, since every prime divisor of $d$ is $1\bmod 2n$.

Write $A^-=A\setminus A^+$. The full-support odd modes, all active,
are exactly
\[
 (A^-\times F^+)\ \cup\ ((A^+\setminus\{1\})\times F^-).
\]
\proofstep{Degree at least five: the general case}
For $n\ge5$ and $F^+\ne\varnothing$, fix $\lambda\in F^+$.
For any even $\beta\in A^+$, choose $\alpha\in A^-$; then
$\alpha\beta\in A^-$. The quotient of the two full-support modes
$(\alpha\beta,\lambda)$ and $(\alpha,\lambda)$ is $(\beta,1)$.
This gives $A^+\times\{1\}\subseteq V$.

Next, fix a nonprincipal even character in $A^+$, which exists
because $|A^+|=(n-1)/2\ge2$. Quotients of pairs in the second
family give $\{1\}\times X^+$, by the pairwise-quotient property
of $F^-$. Thus $A^+\times X^+\subseteq V$.

It remains to test the two parities independently. The quotient
$(A\times X)/(A^+\times X^+)$ is a group of order four, identified
with the two sign coordinates. The first and second families
contain elements of signs $(-1,1)$ and $(1,-1)$, respectively.
These signs generate the quotient, so $V=A\times X$. This
argument proves that the fibre size is one without requiring a
list of all active modes; modes that lack full support cannot
change the result once the full dual has been generated.

\proofstep{Degree at least five: the exceptional case}
The only remaining case for $n\ge5$ is $b=2$, or $d=2n+1$ prime. Write
$\kappa_d$ for its quadratic character. The full-support odd modes
are $(\alpha,\kappa_d)$ with $1\ne\alpha\in A^+$. The $A$-only modes
are killed by the omitted Euler factor at $d\equiv1\pmod n$.
For $n\ge7$, $|A^+|\ge3$, so quotients of the pairs generate
$A^+\times\{1\}$ (use a generator and its square in $A^+$).
One pair then gives $(1,\kappa_d)$, and the indicated pairs generate
$A^+\times X$, which contains any $X$-only mode; the index is two.
For $n=5$ the only full-support mode is the product of the two
quadratic characters, and the $X$-only mode is killed by $(5/11)=1$.
The index is four.

\proofstep{Degree three}
For $n=3$, write $\kappa_3$ for the nonprincipal character of $U_3$.
The mode $(\kappa_3,1)$ is killed since all primes of $d$ are $1\bmod3$.
An active $X$-only mode exists exactly when $3\notin T_{p,d}=\langle p\rangle$:
these are the active modes at $d$ surviving the extra factor
$1-\lambda_d(3)$. Except for prime-power $d$ with $b=2,4$, the
full-support modes $\{\kappa_3\}\times F^+$ generate $A\times X^+$
by the pairwise-quotient property. For every $d>1$ dividing $D_3(p)$, we have $\ord_d(p)=3$.
Consequently $3\in\langle p\bmod d\rangle$ implies $d\mid 3^3-1=26$.
Since $d$ is odd, this forces $d=13$. Conversely, for $d=13$,
both $3$ and $p$ have order three modulo $13$, and $U_{13}$ has a
unique subgroup of that order. Hence an active $X$-only mode exists
whenever $d\ne13$. Outside the two small cases it enlarges
$A\times X^+$ to $A\times X$, giving index one.
For $b=2$ we have $d=7$:
there are no full-support modes, and the sole odd $X$-mode survives
since $(3/7)=-1$, giving index two. For $b=4$ we have $d=13$:
$3\in\langle p\rangle$ (the subgroup of order three), and the single
full-support mode has order two, giving index four.

\proofstep{Separate different orders}
To separate orders, every $r\mid D$, $r>1$, has a primitive active mode
by Lemma~\ref{lem:primitive-witness}. So does $r=n$. For $r=nd$,
$n\ge5$, choose a primitive character of modulus $d$ trivial on $p$
and a nonprincipal character at $n$ with complementary parity.
For $n=3$ use a primitive even character supplied by
Lemma~\ref{lem:primitive-witness}, available except at $d=7$.
In all these cases the product is primitive odd of conductor $r$.
Two orders each admitting a primitive active mode can only match
if each divides the other, by Lemma~\ref{lem:primitive-comparison}.
The remaining order $21$ has precisely the profiles of order $7$
by Lemma~\ref{thm:global-primitive}, which also excludes any further
competitor. This proves the classification.
\end{proof}

\section{Verification of the auxiliary twists}\label{app:twists}
There are two separate tasks in this appendix. The first constructs
one fixed auxiliary lift that works on the whole subgroup $C_0$,
under the hypotheses of Lemma~\ref{lem:adaptive-auxiliary}. The second
handles the remaining small prime-factor patterns of $p-1$; there the
choice of lift can depend on the first ideal. In both arguments the
test for equality of ideals has two parts: force equality of exact
orders, then eliminate the possible multipliers within that order.

\subsection{Uniform auxiliary twists}

\begin{proof}[Proof of Lemma~\ref{lem:adaptive-auxiliary}]
For $d>1$ dividing $D$, put $Y_d=\widehat{U_d/\langle p\rangle}$ and
let $F_d$ be the set of its characters nonprincipal on every local
prime-power factor. Put $Y_1=F_1=\{1\}$. The proof of
Theorem~\ref{thm:uniform-pary} shows that $F_d$ generates $Y_d$:
for $d>1$, its odd members with nonzero $L$-values already generate
$Y_d$, by the argument in that proof.
Moreover its pairwise quotients generate $Y_d$ whenever $d$ has at
least two prime factors: apply Lemma~\ref{lem:two-coordinate} to any
$\beta\in Y_d$ with target $(1,1)$. If $d$ is a prime power, then
$F_d=Y_d\setminus\{1\}$, and its pairwise quotients generate $Y_d$
provided $|Y_d|\ge4$.

\proofstep{Auxiliary lifts of order $n^a$ (case (1))}
The twisted order is always $n^a d$, $d\mid D$; indeed the
$n$-component of $\xi$ has order dividing $n$. Each such order has a
primitive odd mode trivial on $p$: use Lemma~\ref{lem:primitive-witness}
on $d$ (or the trivial factor if $d=1$), and choose a primitive character
of modulus $n^a$ of complementary parity. Both parities are available (a faithful character and its square)
since $a\ge2$, and $p\equiv1\pmod{n^a}$. Equality of ideals forces the
orders to coincide, by Lemma~\ref{lem:primitive-comparison} in both
directions.

For two equal-order candidates, let $g$ be the multiplier
carrying one twisted character to the other. Its $n^a$-component
$g_n$ lies in the kernel of reduction to $U_{n^{a-1}}$. To see this,
choose a generator of the subgroup of characters of order dividing
$n^a$. Write the fixed auxiliary component as its $b$th power,
where $n\nmid b$. The two twisted $n$-components have unit exponents
$b+n^{a-1}j$ and $b+n^{a-1}j'$ for some $j,j'$. The multiplier
relating them is their quotient modulo $n^a$; reducing that quotient
modulo $n^{a-1}$ gives $1$. For a fixed $\lambda_d\in F_d$, choose a primitive character
$\alpha$ on $U_{n^a}$ of complementary parity. Both $\alpha\lambda_d$
and $\alpha^{-1}\lambda_d$ are active by Lemma~\ref{lem:nonvanish}.
Consequently
\[
 \alpha(g_n)^2=1.
\]

Indeed, the two active modes give
$\alpha(g_n)\lambda_d(g_d)=1$ and
$\alpha(g_n)^{-1}\lambda_d(g_d)=1$, where $g_d$ is the component
of $g$ modulo $d$. Dividing eliminates the unknown $d$-component.
The value $\alpha(g_n)$ has order dividing the odd prime $n$,
because $g_n$ belongs to the order-$n$ reduction kernel. The only
such root of unity whose square is one is one itself. Thus
$\alpha(g_n)=1$. A primitive character of modulus $n^a$ restricts
nontrivially to the last reduction kernel, which has prime order,
so $g_n=1$. For every $\lambda_d\in F_d$, the same complementary
parity choice then gives $\lambda_d(g_d)=1$. Since $F_d$ generates $Y_d$, the remaining
component belongs to $\langle p\rangle$. The twist is Frobenius-fixed,
so the original characters are conjugate.

\proofstep{Auxiliary lifts of order prime to $n$ (cases (2) and (3))}
Here $k$ is coprime to $nD$ and has primitive characters of
both parities: for odd $k$ use a faithful character and its square,
and for $k=8,16$ use characters nontrivial at $1+k/2$ with either
value at $-1$. All twisted orders are $kr$, $r\mid nD$. They admit
primitive odd modes trivial on $p$: use a primitive character on the
$d$-part, a nonprincipal character at $n$ if present, and the required
parity at $k$. Thus equality of ideals forces equal orders. A multiplier
$g$ between two such candidates has $k$-component one because the
$k$-part of the character is fixed. If $r=d$, the full-support modes
project onto $F_d$, so the $d$-part is determined modulo Frobenius.
If $r=nd$ with $d>1$, write $A=\widehat U_n$. The full-support odd
modes project onto all pairs in $(A\setminus\{1\})\times F_d$.
For $n\ge5$ the quotients of the nonidentity elements of the cyclic
$A$ generate $A$: if $\alpha$ generates $A$, then both $\alpha$
and $\alpha^2$ are nonidentity and their quotient generates $A$.
Fixing any $\lambda_d\in F_d$ and taking quotients of projected
pairs therefore gives $A\times\{1\}$. Multiplying a projected
pair by the inverse of its first coordinate gives $(1,\lambda_d)$.
Since $F_d$ generates $Y_d$, the projected pairs generate
$A\times Y_d$.
For $n=3$ there is a unique nonprincipal character in $A$.
The pairwise quotients of $F_d$ generate $\{1\}\times Y_d$ and a
single pair supplies the $A$-component, unless $|Y_d|=2$ with $d$ a prime power. The latter forces
$d=7$. The case $r=n$ itself is immediate since every nonprincipal
character at $n$ occurs in the projection.

\proofstep{The remaining cubic-degree order}
For the remaining case $n=3$, $r=21$, the full-support modes detect
$\kappa_3\kappa_7$, the product of the two quadratic characters. A
primitive even $\psi$ modulo $k$ with $\psi(3)\ne-1$ or $\psi(7)\ne1$
provides an additional active mode: $\psi\kappa_7$ in the first case,
$\psi\kappa_3$ in the second, since $\kappa_7(3)=-1$ and $\kappa_3(7)=1$.
Either completes the dual. For $k=5$ the nonprincipal even character
has $\psi(7)=-1$. For a prime $k>7$ (here $7\nmid k$), a faithful
character of $U_k/\langle-1\rangle$ or its square has $\psi(3)\ne-1$;
both are nonprincipal and primitive. For $k=16$, a faithful character
of $U_{16}/\langle-1\rangle$ is primitive even and takes an order-four
value at $3$.
\end{proof}

\subsection{The residual selection rule}

\begin{proof}[Proof of Lemma~\ref{lem:residual}]

\proofstep{Set up the residual candidates}
By Lemma~\ref{lem:central}, the first ideal determines the prime-field
restriction. In the nonmaximal regime, the $n$-primary component
of the original character now has order at most $n$. Thus its
prime-field restriction determines its entire
prime-to-$n$ base-field component $\theta$, a norm lift of order
$k\mid 2^b3^c$, and we may choose the cancelling twist to remove
precisely $\theta$. Write $\chi=\theta\xi$, $\xi\in C_0$. All
candidates with the first observed ideal have the same $\theta$.
If $\ell=2n+1$ is not prime or does not divide $D$, the trivial-restriction
classification in Proposition~\ref{thm:central-fibres} gives injectivity, so the cancelling label suffices.
Otherwise $c=1$: if $c=0$, then $p=\ell$ or $p=4n+1\equiv-1\pmod\ell$,
neither consistent with $\ord_\ell(p)=n$. In particular a cubic
auxiliary norm lift is available. By Proposition~\ref{thm:central-fibres},
only candidates of order $n\ell$ could be ambiguous after cancellation.

Write $s_0=n\ell$. If ordinary cancellation fails to distinguish two candidates, both underlying characters have order $s_0$. The selection rule either uses cancellation, exploiting any additional constraints from the first ideal, or inserts the cubic lift to resolve this exceptional order. Mixed candidate orders must also be distinguished.

\proofstep{The selection rule}
Fix a cubic norm lift $\vartheta$. The second observation is at a
norm lift $\nu$ given by the following table.
\[
\begin{array}{c|l|l}
 k & \text{Condition} & \nu\\ \hline
 1 & \text{first fibre is a single orbit} & 1\\
 1 & \text{first fibre is not a single orbit} & \vartheta\\
 3,4,6,12 & \text{all first ideals} & \theta^{-1}\\
 2,\ n\ge7 & \text{first profile detects order }2n\ell & \theta^{-1}\vartheta\\
 2,\ n\ge7 & \text{otherwise} & \theta^{-1}\\
 2,\ n=5 & \text{first profile is constant} & \theta^{-1}\vartheta\\
 2,\ n=5 & \text{otherwise} & \theta^{-1}
\end{array}
\]
The tests for $k=2$ use the full first ideal profile. In the fourth row,
order detection is the Fourier-coefficient test proved below. All choices
are fixed functions of the first ideal.

\proofstep{Verify the case $k=1$}
The first ideal already is the trivial-restriction
observation. If it is ambiguous, all its candidates have order $n\ell$,
and the cubic auxiliary of Lemma~\ref{lem:adaptive-cubic} suffices.

\proofstep{Verify the cases $k=3,4,6,12$}
Choose cancellation as the second label.
Suppose both ideals agree for two candidates. By the trivial-restriction
classification they are conjugate unless $\xi,\xi'$ both have order
$n\ell$. For this order, let $g$ be a multiplier carrying $\xi$ to
$\xi'$ (extended by one on the $k$-component), and let $\alpha$ be a
faithful character modulo $n$. The first ideal detects the mode whose
restriction on $U_{n\ell}$ is $\alpha\kappa_\ell$, by the following
choices of the additional factor. For $k=3,6$ take $\kappa_3$; for
$k=4,12$ take the nonprincipal character $\kappa_4$ modulo $4$.
For $k=3,4$ the resulting odd character is nonprincipal at every
prime dividing the modulus. For $k=6$
the omitted Euler factor at $2$ is nonzero since
$\alpha(2)\notin\{1,-1\}$ and the other factors have values in
$\{1,-1\}$ at $2$; for $k=12$ the omitted factor at $3$ is nonzero
since $\alpha(3)\notin\{1,-1\}$ and the other values at $3$ are signs.
These inequalities follow from faithfulness and $n\ge5$, since
$2,3\not\equiv\pm1\pmod n$. Thus the first ideal forces the first equation below. At the cancelling
label the full-support odd mode $\alpha^2\kappa_\ell$ is active on
$U_{n\ell}$, giving the second equation:
\[
\begin{aligned}
 \alpha(g_n)\kappa_\ell(g_\ell)&=1,\\
 \alpha(g_n)^2\kappa_\ell(g_\ell)&=1.
\end{aligned}
\] The same two equations as in
Lemma~\ref{lem:adaptive-cubic} prove rigidity for every $n\ge5$.

\proofstep{Verify the case $k=2$, $n\ge7$}
Choose a nonprincipal even character
$\beta$ modulo $n$ with $\beta(2)\kappa_\ell(2)\ne1$. Such a character
exists: a faithful character of $U_n/\langle-1\rangle$ has nonidentity
value at $2$; if its value is $-1$ and $\kappa_\ell(2)=-1$, its square
is still nonprincipal and has value one. The odd primitive mode
$\lambda=\beta\kappa_\ell$ of conductor $n\ell$ therefore survives
inflation to order $2n\ell$. Its normalized Fourier coefficient
at this order has nonzero absolute value, independent of the unit
exponent.

To make the test explicit, put $s_0=n\ell$ and let $B(s)$
be the absolute value of the normalized coefficient for any character
of order $2s$ with $s\mid nD$. By \eqref{eq:normalized-coeff}, $B(s)=0$
if $s_0\nmid s$, and $B(s_0)>0$. For $s_0\mid s$, the common omitted
Euler factor at $2$ cancels, and $\varphi(2s)=\varphi(s)$ gives
\[
 \frac{B(s)}{B(s_0)}=
 \prod_{q\mid s_0}q^{-(v_q(s)-v_q(s_0))}
 \prod_{\substack{q\mid s\\q\nmid s_0}}
 \frac{|1-\lambda(q)|}{q^{v_q(s)-1}(q-1)}.
\]
Every new prime $q$ divides $D$ and hence $q\ge2n+1$; each corresponding
factor is at most $2/(q-1)<1$. An increase of an existing exponent
also gives a factor strictly less than one. Thus $B(s)<B(s_0)$ for
every proper multiple of $s_0$, including when an Euler factor
vanishes. Equality with the known nonzero value $B(s_0)$ is therefore
an exact test for $s=s_0$, using only the first ideal profile.
If it is, choose the second twist to remove $\theta$ and insert the
fixed cubic lift of Lemma~\ref{lem:adaptive-cubic}. Otherwise
cancellation alone suffices.

\proofstep{Verify the case $k=2$, $n=5$}
The possible primes in this case are $31$ and $61$. The latter
has order ten modulo $11$, so $p=31$. For $p=31$, consider the first
profile of the character $\theta\xi$ of order $2s$, $s\mid5D$.
For $s>1$ its profile is constant precisely when $2\in T_{31,s}$,
by the Fourier criterion and the omitted Euler factor at $2$
(the unit group modulo $2s$ is that modulo $s$). By
Proposition~\ref{thm:central-fibres}, for $s\ne55$ one has
$T_{31,s}=\langle31\rangle$; membership of $2$ would imply
$s\mid2^5-1=31$, impossible for $s>1$ dividing $31^5-1$.
For $s=55$, the sole active mode is $\kappa_5\kappa_{11}$ and its
value at $2$ is one. This is the known pure Gauss-sum case
$(r,n,p)=(110,5,31)$ of \cite[Theorem~3.9]{MomiharaPure}; the argument
here identifies it among the possible first-observation profiles.
The order-$2$ character ($s=1$) also has constant profile.

Therefore a constant first profile has precisely
the possible underlying orders $s=1,55$, and a nonconstant profile
excludes $55$. In the former case remove $\theta$ and insert the
cubic lift; Lemma~\ref{lem:adaptive-cubic} separates the order-$55$
candidates and excludes equality with the order-$3$ ideal arising
from $s=1$. In the latter case choose cancellation. This completes
all cases with a second label determined by the first ideal.

\end{proof}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The authors take full responsibility for the content of the manuscript.

\end{document}